\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx,booktabs,adjustbox}
\usepackage{amsthm}
\usepackage[
  hypertexnames=false,colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Orbital Magnetoconductance and Eigenstate Tails from a Metal to a Localized Wire},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{remark}

\begin{document}

\title{Orbital Magnetoconductance and Eigenstate Tails from a Metal to a Localized Wire}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Provincial Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.0.0, 3 January 2027}

\begin{abstract}
How do the typical amplitude localization length and the far-tail decay length of averaged eigenstate intensities respond to an orbital magnetic field in a disordered wire, and can the closed tail be measured with leads attached? On a spinless Anderson strip with independent site energies, open sides, and one shifted boundary row, resolving transverse modes before widening yields a magnetic length $L_B$ set by the speed-weighted centroid variance. We derive the exact metallic Gaussian law as a function of $L/L_B$, the full conductance distribution on the localization scale, and the long-wire logarithmic and positive-moment exponents as functions of $m=\xi/L_B$, with $\xi$ the zero-field amplitude length. Replacing leads by hard walls on the same wire shows that the same-eigenstate intensity correlation and the mean conductance share one decay rate $L_*(M)$ at limiting mass $M=\lim m$, with $L_*(0)=1/2$, $1/4<L_*(M)<1/2$ for all finite $M>0$, $L_*(M)-1/4=\Theta(1/M)$ at large $M$, and $L_*(\infty)=1/4$. In the distinct transversely diffusive Kolesnikov--Efetov projected theory, every exponential moment below order $1/2$ stays finite near zero field, ruling out a weak-field $e^{-|s|/4}$ tail.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

A real orbital magnetic field breaks time-reversal symmetry in a disordered conductor, yet the field scale on which it acts depends sharply on whether transport is metallic or localized. In a diffusive metal of length $L$, weak localization and universal conductance fluctuations cross over on the scale of the whole sample, controlled by the ratio $L/L_B$ of sample length to magnetic length $L_B$. Deep in the localized regime, two distinct exponential lengths govern a quasi-one-dimensional wire: the typical amplitude localization length $\xi_{\mathrm{typ}}$, which sets the slope of $-\log g$ for the Landauer conductance $g$, and the decay length of the averaged far tail, which governs both the arithmetic mean conductance $\mathbb{E}g$ and the two-point intensity correlation of a single normalized eigenstate. When a weak orbital field is turned on, how do these two lengths respond, and can the closed-wire eigenstate tail be read directly from an open two-terminal transmission measurement?

This question became acute after Kolesnikov and Efetov (KE)~\cite{KE1999,KE2000} predicted, within a one-dimensional supersymmetric sigma model obtained by transverse diffusion projection, that an arbitrarily weak magnetic field adds a positive slow tail decaying at the strong-field rate $1/4$ (in units of the zero-field amplitude length $\xi$) to the bulk averaged intensity correlation of a single normalized eigenstate, while typical zero-field-like decay proceeds at rate $1/2$. Numerical transmission studies by Schomerus and Beenakker (SB)~\cite{SB2000} observed a smooth crossover of the mean logarithm of conductance, raising a sharper physical issue: because rare near-resonant transmissions dominate $\mathbb{E}g$ over $\mathbb{E}\log g$~\cite{Tartakovski1995,SB2000}, and because an open lead broadens levels while a closed eigenstate carries a global normalization denominator over the entire wire~\cite{KEComment2000,KZ2001}, open logarithmic transport does not by itself settle the behavior of closed averaged eigenstate tails.

We answer both questions directly across the full crossover from a metal to a localized wire, tracking the microscopic geometry, field calibration, and order of limits explicitly. On a spinless Anderson strip with independent identically distributed (iid) site energies, open sides, and one shifted boundary row, resolving the transverse modes before widening defines an orbital magnetic length $L_B = \xi/m$ from the speed-weighted variance of the standing-wave centroids. In a metal, weak localization and conductance fluctuations depend on $z = L/L_B$; in a localized wire, by contrast, both the typical logarithmic conductance slope $\rho_{\mathrm{loc}}(M)$ and the positive-moment decay rates $L_M(q)$ depend only on $M = \lim(\xi/L_B)$ and not on $L/L_B$. Replacing the ideal leads by hard walls on the same wire leaves the exponential decay rate of the same-eigenstate weighted intensity correlation equal to that of the arithmetic mean conductance, namely the half-order left limit $L_*(M) = \lim_{p\uparrow 1/2} L_M(p)$, which satisfies $L_*(0)=1/2$, stays strictly inside $(1/4,1/2)$ at every finite positive $M$, approaches $1/4$ as $\Theta(1/M)$ at large $M$, and reaches $L_*(\infty)=1/4$. Separately, in KE's own transversely diffusive one-dimensional supersymmetric theory---where both exterior lengths go to infinity at positive spectral width before the width vanishes---every spatial exponential moment of order $c<1/2$ remains finite in a neighborhood of zero field, excluding a weak-field $e^{-|s|/4}$ tail without conflating typical transmission with averaged eigenstate intensity.

Long technical derivations are collected in the two-part Supplemental Material, whose section and equation numbers are local to each technical chapter: Part~I treats the open and closed Anderson strip, angular relaxation, open saturation, mode calibration, and strict intermediate-field bounds; Part~II treats the KE projected supersymmetric action, its geometric array realization, fixed-width strips, and the reciprocal transfer diffusion. Below we give exact theorem conditions and explain the mechanism of each proof.

\section{Lattice wire, mode centroids, and field calibration}
\label{sec:model}

\subsection{The open-boundary Anderson strip}

Consider elastic, zero-temperature, spinless transport in units of $e^2/h_{\mathrm{P}}$ on a rectangular lattice strip of $n\ge 2$ rows and $L$ longitudinal layers with unit longitudinal hopping. In the Landau gauge along the wire, the stationary Schr\"odinger equation inside the sample is
\begin{equation}
A_l \psi_{l+1} + A_{l-1}^* \psi_{l-1} + (T + V_l)\psi_l = E\psi_l,
\label{eq:lattice}
\end{equation}
where the longitudinal Peierls phase matrix is
\begin{equation}
A_l = e^{-ibY}, \qquad b = \frac{2\pi B a_x a_y}{\Phi_0},
\label{eq:peierls}
\end{equation}
with $\Phi_0 = h_{\mathrm{P}}/|e|$, lattice spacings $a_x,a_y$, and centered transverse coordinate $Y_{yy} = y - (n+1)/2$ for $y=1,\dots,n$. The transverse Hamiltonian $T$ is an open chain with nearest-neighbor hopping $j>0$ and a first-row boundary potential $\alpha j$ with $0<\alpha<1$. Ideal leads attached to both ends retain the same transverse chain $T$ with $A_l=1$ and $V_l=0$. Inside the sample, $V_{ly} = \lambda v_{ly}$ is diagonal with real iid site energies $v_{ly}$ of mean zero, unit variance, and fixed distribution. The weak-disorder reduction for open transport requires only finite second moments; the paired closed-box spectral measurement in Sec.~\ref{sec:closed} uses either standard Gaussian $v_{ly}$ or uniform $v_{ly}$ on $[-\sqrt{3},\sqrt{3}]$. Around every elementary plaquette the ordered product of hopping phases equals $e^{\pm ib}$. Throughout, $*$ denotes the adjoint, an overbar denotes entrywise complex conjugation, and superscript $T$ denotes transpose.

With unit-current lead modes, the Landauer conductance including both contacts is
\begin{equation}
g = \Tr(\mathsf{t}^*\mathsf{t}) = \sum_{i=1}^{n} T_i,
\label{eq:landauer}
\end{equation}
where $\mathsf{t}$ is the $n\times n$ transmission amplitude and $T_i\in[0,1]$ are the transmission eigenvalues. We fix the energy strictly inside the all-propagating band,
\begin{equation}
|E| + 2j < 2.
\label{eq:band}
\end{equation}
Let $(e_i,\phi_i)$ be the real orthonormal eigenpairs of $T$. By positivity of $2jI\pm T$, every eigenvalue satisfies $|e_i|<2j$, so $2\cos k_i = E - e_i$ defines $n$ propagating wave numbers $k_i\in(0,\pi)$ with a uniform velocity margin. For open transport we exclude nontrivial signed sums of up to four $k_i$'s congruent to $0\pmod{2\pi}$ after collecting equal terms; over all widths $n\ge 2$, this removes only a countable set of energies. Writing $\mu$ for the empirical average over the $n$ transverse modes, define the inverse speeds $d_i$, standing-wave centroids $c_i$, and speed-weighted moments
\begin{align}
d_i &= (2\sin k_i)^{-1}, & c_i &= \phi_i^T Y \phi_i, \nonumber \\
a &= \frac{\mu(d)}{\mu(1/d)}, &
c_v &= \frac{\mu(c/d)}{\mu(1/d)}, \nonumber \\
s_c^2 &= \frac{\mu((c-c_v)^2/d)}{\mu(1/d)}.
\label{eq:mode_params}
\end{align}
The dimensionless length and magnetic mass coordinates for independent sites are
\begin{align}
\xi &= \frac{n}{a\lambda^2}, & x &= \frac{L}{\xi}, \nonumber \\
w &= \frac{nb}{\lambda^2}, & m &= \frac{2s_c}{a}|w|,
\label{eq:iid_coords}
\end{align}
so that $mx = 2s_c|b|L$.
Here $\xi$ (in layers) is the asymptotic zero-field amplitude localization length, and $L_B = \xi/m = (2s_c|b|)^{-1}$ is the magnetic length entering transport. In particular, $x=L/\xi$ compares the wire length to localization, $m=\xi/L_B$ compares localization to the magnetic length, and their product $mx = L/L_B$ compares the sample length to the magnetic length.

In the ordered weak-disorder limit for Eq.~\eqref{eq:lattice}, we first send $\lambda\downarrow 0$ at fixed $n,x,w$ (rounding $L$ to layers), and then let $n\to\infty$ with $x$ and $w$ moving. Note that $b = w\lambda^2/n$ tends to zero in the inner limit even along sequences whose limiting mass $M=\lim m$ diverges in the outer limit. Sufficient simultaneous lattice sequences for open measurements are given in Sec.~\ref{sec:simul}.

\subsection{Why the effective area is small}

Because $\lambda\downarrow 0$ is taken at fixed width $n$, weak disorder resolves even the closest transverse subbands before the strip widens. To first order in $b$, both right- and left-moving longitudinal roots of a single clean standing wave $\phi_i$ shift by the same amount $bc_i$. A common displacement across all modes drops out of reflection. As $n\to\infty$, the empirical mode distribution converges to uniform $\theta\in(0,\pi)$ with limiting inverse speed and centroid
\begin{align}
d(\theta) &= \bigl[4 - (E - 2j\cos\theta)^2\bigr]^{-1/2}, \nonumber \\
c(\theta) &= -\frac{\alpha(\cos\theta - \alpha)}{2(1 - 2\alpha\cos\theta + \alpha^2)}.
\label{eq:continuum_dc}
\end{align}
Hence the transverse lever arm $s_c$ stays of order one lattice row rather than growing linearly with $n$. By contrast, the geometric magnetic phase enclosing a localization rectangle of length $\xi$ and width $n-1$ is $b\xi(n-1) = w(n-1)/a$, which grows linearly with $n$ at fixed nonzero $m$. Physically, transverse motion between scattering events is ballistic; a standing-wave reflection from the side walls cancels the bulk transverse area~\cite{KM2002}, leaving only the asymmetric boundary shift $\alpha j$ to produce mode-dependent centroids. When $\alpha=0$ (equal walls), every $c_i=0$ by mirror symmetry and the clean roots remain opposite, preserving exact reciprocal pairing in this weak-disorder limit. Neither Eq.~\eqref{eq:continuum_dc} nor its width convergence is uniform as $\alpha\uparrow 1$.

\subsection{Anisotropic scattering and imaginary-current feedback}

Real iid site potentials couple modes through the anisotropic rate table
\begin{equation}
S_{ij} = d_i d_j \sum_{y=1}^{n} \phi_i(y)^2 \phi_j(y)^2,
\label{eq:S_table}
\end{equation}
which governs both forward and backward scattering. In the scattering clock $s = \lambda^2 L = nx/a$, the leading angular evolution of the mean reflection intensities is governed by the empirical kernel equation (Supplemental Material, Part~I, \emph{Angular relaxation and the radial entrance}, Secs.~1--2)
\begin{equation}
\dot{W}_s = -2\mu(d)(D W_s + W_s D) + l_s \otimes l_s,
\label{eq:W_kernel}
\end{equation}
with $l_s = d + W_s d$, $W_0 = 0$, $D = \mathrm{diag}(d_i)$, and mean reflection deficit $r_s = \mu(1 - W_s 1)$, where kernels act against $\mu$. The normalized transmitted angular profile relaxes to $\pi_i \propto (l_\infty)_i/d_i$, with centroid $c_* = \pi(c)$.

A naive direct-injection estimate into the transpose defect $d_{\mathrm{a}} = \|R - R^T\|_F^2/2$ of the reflection matrix $R$ gives a squared mass
\begin{equation}
m_{\mathrm{direct}}^2 = \frac{4w^2}{a\mu(d)}\,\mu\bigl[(c - c_*)^2/d\bigr].
\label{eq:m_direct}
\end{equation}
However, the reciprocal cross-defect $C = 1 - R^* R^T$ carries an imaginary weighted trace $\nu(D) = \ImPart\Tr(DC)$ that acquires a nonzero steady lag under the orbital field. Because the opposite defect $1 - R^T R^*$ equals $\bar{C}$, the split loss in $d_{\mathrm{a}}$ contains $-|\Tr(DC)|^2/a$ rather than just the negative square of its real part. The squared imaginary lag subtracts a strictly positive term whenever $c_* \ne c_v$:
\begin{equation}
m^2 = m_{\mathrm{direct}}^2 - \frac{4w^2}{a^2}(c_* - c_v)^2 = \frac{4s_c^2}{a^2} w^2.
\label{eq:m_net}
\end{equation}
This feedback shifts the effective centering from the transmitted angular equilibrium $c_*$ to the speed-weighted mean $c_v$ in Eq.~\eqref{eq:mode_params}. Crucially, the exact same subtraction enters the limiting generator for all smooth future conductance observables, not merely the instantaneous trace defect (Supplemental Material, Part~I, \emph{Independent sites}, Secs.~1--2 and 6).

\subsection{Comparison with fast forward mixing}

To separate universal features of the conductance law from specifics of the iid potential, we also consider a second microscopic realization in which forward mode mixing is accelerated relative to backscattering. Keep Eq.~\eqref{eq:lattice} with Gaussian iid $v_{ly}$ and add a real block-filtered component, independent across rows and across blocks of $q$ layers:
\begin{equation}
V_{rq+a',y} = \lambda\bigl(v_{rq+a',y} + \eta^{-1}\sqrt{q}\,p_{a'}\zeta_{ry}\bigr),
\label{eq:filtered_pot}
\end{equation}
for $0\le a'<q$, where $v,\zeta$ are independent standard normals. Require separated forward differences and backward sums of the clean wave numbers,
\begin{equation}
\max_{i,l}|k_i - k_l| < \omega_0 < \omega_1 <
\min_{i,l}\operatorname{dist}(k_i + k_l, 2\pi\mathbb{Z}),
\label{eq:band_sep}
\end{equation}
uniformly in $n$ (for example $j=0.2$ and $0.6<E<0.8$), and exclude nontrivial signed four-root resonances even modulo rational multiples of $2\pi$. A real binomial-tail filter of range $q = O(\log(2/\eta))$ achieves modulus $1+o(1)$ on the forward band and $o(\eta)$ on the backward band, so forward mixing occurs over $O(\eta^2/\lambda^2)$ layers while backscattering remains $O(1/\lambda^2)$ (Supplemental Material, Part~I, \emph{Invariant transfer}, Sec.~2; a three-layer alternative with $j = j_0\eta^2$ appears in Sec.~10 of that chapter).

Forming the mode-overlap graph Laplacian $(\mathcal{L}v)_i = \sum_l S_{il}(v_i - v_l)$ from Eq.~\eqref{eq:S_table}, define
\begin{align}
D_n &= n^{-1}\sum_{i,l} S_{il}, & C_n &= c^T \mathcal{L}^+ c, \nonumber \\
\xi &= \frac{n+1}{D_n \lambda^2}, & x &= \frac{L}{\xi}, \nonumber \\
m &= \sqrt{\frac{8n C_n}{D_n}}\,\frac{\eta|b|}{\lambda^2},
\label{eq:filt_coords}
\end{align}
where the pseudoinverse $\mathcal{L}^+$ acts on the complement of constants. At fixed hopping, $D_n\to \mu_\infty(d)^2$ and $C_n/n\to \mu_\infty(c^2/d)/\mu_\infty(d)>0$ with Eq.~\eqref{eq:continuum_dc}. The ordered limit takes $\lambda\downarrow 0$ at fixed $n,\eta,x,m$, then $\eta\downarrow 0$ at fixed $n,x,m$, and finally $n\to\infty$. Here $\mathcal{L}^+$ integrates centroid fluctuations during fast forward mixing. Even when all modes share the same inverse speed $d$, the leading coefficient of $(n\eta b/\lambda^2)^2$ in Eq.~\eqref{eq:filt_coords} is $8\operatorname{Var}(c)/d^4$, twice the iid coefficient $4\operatorname{Var}(c)/d^4$ of $(nb/\lambda^2)^2$ in Eq.~\eqref{eq:iid_coords}, because backscattering also relaxes the angular current in the iid wire. Both realizations are used for open transport in Sec.~\ref{sec:open}; when closing the wire in Sec.~\ref{sec:closed}, we work directly with the iid potential of Eq.~\eqref{eq:lattice}, while the closed filtered strip is summarized in Sec.~\ref{sec:comparison}.

\section{Open magnetoconductance: metal, crossover, and localization}
\label{sec:open}

\begin{figure*}[t]
\centering
\includegraphics[width=0.96\textwidth]{Scales.pdf}
\caption{(a) Paired measurement on the same disordered Anderson strip with open side walls, first-row shift $\alpha j$ (highlighted edge), and uniform orbital flux $b$ per plaquette. Top: ideal field-free leads attached to measure the open Landauer conductance $g=\Tr(\mathsf{t}^*\mathsf{t})$ across length $L=x\xi$ (or the full box $x_{\mathrm{op}}\xi$). Bottom: leads replaced by hard walls with exterior segments $l_-,l_+\ge 4\xi$ and interior probe sections $l_0,l_1$ separated by $X\xi$ to measure the same-eigenstate weighted intensity correlation $C_{\mathrm{lev}}(X)$ in Eq.~\eqref{eq:C_lev}. Metallic interference responds to $z=L/L_B$, whereas both localized rates respond only to $m=\xi/L_B$. (b) Exact analytic metallic crossover from Theorem~\ref{thm:open}, Eq.~\eqref{eq:metal}: weak-localization mean shift $-F(z)$ (solid curve, from $-1/3$ at $z=0$ to $0$ as $z\to\infty$) and conductance variance $1/15 - 3F'(z)/(2z)$ (dashed curve, from $2/15$ to $1/15$) plotted against $z=L/L_B$. Along $m=X^{-1/2}$ one has $z=\sqrt{X}\to\infty$ while the localized rates remain pinned at their reciprocal values.}
\label{fig:scales}
\end{figure*}

\subsection{Universal open crossover theorem}

To state the universal wide-wire distribution at finite scaled length $x>0$ and finite magnetic mass $M\ge 0$, introduce an auxiliary dimension $k\ge 2$, start from zero reflection $R(0)=0$, and let $R(x)$ solve the Stratonovich stochastic differential equation
\begin{equation}
dR = dB^* - R\,dB\,R + \frac{iM}{2\sqrt{k(k-1)}}\bigl(dH^T R - R\,dH\bigr),
\label{eq:inv_sde}
\end{equation}
with conductance $g_{k,M}(x) = \Tr(1 - R^* R)$. Here $B = B^T$ (unrelated to the physical field in Eq.~\eqref{eq:peierls}) is circular complex symmetric Brownian noise whose upper entries are independent with variance $dx$ off the diagonal and $2dx$ on the diagonal, and $H=H^*$ is independent Hermitian Brownian noise with $dH_{ij}dH_{ab}=\delta_{ib}\delta_{ja}\,dx$. At each fixed width $k=n$, Eq.~\eqref{eq:inv_sde} is the exact limiting reflection equation of the filtered strip~\eqref{eq:filtered_pot} after $\lambda\downarrow 0$ and $\eta\downarrow 0$; the finite-width iid strip instead retains nonuniform rates~\eqref{eq:S_table}, a single copy of diagonal backscattering, and deterministic field drift $i(w/a)[c,R]\,dx$.

\begin{theorem}[Open transmission across all scales]
\label{thm:open}
For either the iid strip~\eqref{eq:lattice} with coordinates~\eqref{eq:iid_coords} or the filtered strip~\eqref{eq:filtered_pot} with coordinates~\eqref{eq:filt_coords}, take the specified inner weak-disorder limits at fixed width $n$ and then let $n\to\infty$ with $x$ and $m$ moving at arbitrary relative speeds within each regime below.
\begin{enumerate}
\item \emph{Universal finite-length law.} For every $x>0$ and $M\in[0,\infty)$, the law of $g_{k,M}(x)$ in Eq.~\eqref{eq:inv_sde} converges as $k\to\infty$ to a limiting law $G_M(x)$ satisfying, for every bounded $f\in C^4$ with bounded derivatives through order four,
\begin{equation}
\bigl|\mathbb{E}f(g_{k,M}(x)) - \mathbb{E}f(G_M(x))\bigr|
\le C_{T,K,f}\, k^{-1/3}
\label{eq:k_error}
\end{equation}
for $k^{-1/3}\le x\le T$ and $0\le M\le K$. At $M=0$ and $M=\infty$, the laws $G_0(x)$ and $G_\infty(x)$ are respectively the reciprocal ($\kappa=2$) and broken-symmetry ($\kappa=1$) Dorokhov--Mello--Pereyra--Kumar (DMPK) entrance laws.

\item \emph{Metallic crossover.} For $x\downarrow 0$, $nx\to\infty$, and $mx\to z\in[0,\infty]$, define the classical conductance $g_{\mathrm{cl}} = n r_{nx/a}$ from Eq.~\eqref{eq:W_kernel} for iid sites and $g_{\mathrm{cl}} = (x+1/n)^{-1}$ for filtered sites. Then in distribution and in all fixed moments,
\begin{equation}
g - g_{\mathrm{cl}} \Longrightarrow
\mathcal{N}\!\left(-F(z),\,\frac{1}{15} - \frac{3F'(z)}{2z}\right),
\label{eq:metal}
\end{equation}
where $F(z) = (\coth z)/z - 1/z^2$, extended continuously to $z=0$ and $z=\infty$.

\item \emph{Onset of localization.} For $x\to X\in(0,\infty)$ and $m\to M\in[0,\infty]$, the conductance $g$ converges in law and in all fixed positive and logarithmic moments to $G_M(X)$ for both microscopic realizations, continuously in $(X,M)$.

\item \emph{Localized regime.} For $x=X\to\infty$ and $m\to M\in[0,\infty]$, set $\ell = -\log g$. Then $\ell/X \to \rho_{\mathrm{loc}}(M)$ in $L^1$, and for every fixed $q>0$,
\begin{equation}
-\frac{1}{X}\log\mathbb{E}g^q \longrightarrow
\begin{cases}
L_M(q), & 0 < q < 1/2,\\
L_*(M), & q \ge 1/2,
\end{cases}
\label{eq:loc_rates}
\end{equation}
where $L_*(M) = \lim_{p\uparrow 1/2} L_M(p)$. Both $\rho_{\mathrm{loc}}(M)$ and $L_M(p)$ are continuous on $M\in[0,\infty]$ with $p(1-p)\le L_M(p)\le 2p(1-p)$ and $0\le L_*(M)-L_M(p)\le 2(1/2-p)$. For $t\ge 1$ and $M\le K$, they are approximated by finite-length open readings:
\begin{align}
\rho_{\mathrm{loc}}(M) &= t^{-1}\mathbb{E}[-\log G_M(t)] + O_K(t^{-1}), \nonumber \\
L_M(p) &= -t^{-1}\log\mathbb{E}G_M(t)^p + O_{p,K}(t^{-1}).
\label{eq:finite_open_err}
\end{align}
At the endpoints $M=0$ ($\kappa=2$) and $M=\infty$ ($\kappa=1$), one has $\rho_{\mathrm{loc}}=\kappa$, $L_M(p)=\kappa p(1-p)$, $L_*=\kappa/4$, and the large-deviation law
\begin{equation}
-\frac{1}{X}\log\Pr\bigl(g \ge e^{-vX}\bigr)
\longrightarrow \frac{(\kappa - v)^2}{4\kappa},
\qquad 0 < v < \kappa.
\label{eq:ldp}
\end{equation}
\end{enumerate}
\end{theorem}

Figure~\ref{fig:scales}(b) displays the exact metallic crossover of Eq.~\eqref{eq:metal}. The variance decomposes into a field-independent direct-path contribution $1/15$ plus the cooperon sum $-3F'(z)/(2z) = 6\sum_{j\ge 1}(\pi^2 j^2 + z^2)^{-2}$, decreasing monotonically from $2/15$ to $1/15$ as $z=L/L_B$ runs from $0$ to $\infty$. The mean correction agrees with Crawford, Brouwer, and Beenakker~\cite{CBB2003} after removing spin degeneracy and spin-orbit coupling, while the broken-symmetry variance agrees with the invariant-ensemble calculation of Wang and Wolfs~\cite{WangWolfs2026}. For iid sites, $r_s^{-1} = as + b_n + O(e^{-c_0 s})$ contains a bounded contact intercept $b_n$ (cf.\ Tartakovski~\cite{Tartakovski1995}); omitting $b_n$ alters $g_{\mathrm{cl}}$ by $O(1)$ already at $s\asymp\sqrt{n}$.

Table~\ref{tab:endpoints} summarizes the pure-class localized observables. Notice the separation of scales: taking $m=X^{-1/2}$ drives $L/L_B = \sqrt{X}\to\infty$, completely suppressing weak localization in a metal of the same $L/L_B$, yet leaves every localized rate at its exact reciprocal ($M=0$) value. Changing localized exponents by $O(1)$ requires modifying interference within a localization length ($m=\xi/L_B$ of order unity). Furthermore, Eq.~\eqref{eq:loc_rates} at $q=1$ and $q=2$ shows that the relative variance of an empirical average of $g$ over $s_0$ independent samples equals $(\exp[L_*(M)X+o(X)]-1)/s_0$, growing exponentially in $X$ and explaining the severe sampling difficulty for $\mathbb{E}g$.

\begin{table}[t]
\caption{Pure-class localized observables from Theorem~\ref{thm:open}, in units of the zero-field amplitude localization length $\xi$.}
\label{tab:endpoints}
\begin{ruledtabular}
\begin{tabular}{lcc}
Observable & $M=0$ & $M=\infty$ \\
\hline
Typical log slope $\rho_{\mathrm{loc}}$ & $2$ & $1$ \\
Amplitude length $/ \xi$ & $1$ & $2$ \\
Mean conductance rate $L_*$ & $1/2$ & $1/4$ \\
Mean decay length $/ \xi$ & $2$ & $4$ \\
Log variance per $X$ in Eq.~\eqref{eq:clt} & $4$ & $2$ \\
\end{tabular}
\end{ruledtabular}
\end{table}

For the filtered effective process~\eqref{eq:inv_sde}, a finer Gaussian fluctuation law holds for the logarithm $\ell=-\log g$ at arbitrary joint growth $n,X\to\infty$ with $m\to M\in[0,\infty]$:
\begin{equation}
\frac{\ell - \rho_n(m) X}{\sqrt{X}} \Longrightarrow \mathcal{N}\bigl(0,\sigma^2(M)\bigr),
\label{eq:clt}
\end{equation}
where $\rho_n(m)$ is the infinite-duration mean log slope of Eq.~\eqref{eq:inv_sde} at dimension $n$, approximated at finite time $t$ with the same $O_K(t^{-1})$ error as in Eq.~\eqref{eq:finite_open_err} uniformly in $n$, and the variance rate obeys $\operatorname{Var}(\log g_{n,m}(t))/t + O_K(t^{-1/2})$. Both $\rho_n(m)$ and the variance rate converge locally uniformly to continuous functions of $M$ with endpoint variance rates $4$ and $2$. The wide-first law $G_m(X)$ obeys Eq.~\eqref{eq:clt} centered at $\rho_{\mathrm{loc}}(m)X$ for either microscopic realization. For arbitrary joint growth of $n$ and $X$ in the iid strip, an $o(1)$ rate error per unit length can exceed $X^{-1/2}$ if $X$ grows fast enough relative to $n$, so centering Eq.~\eqref{eq:clt} for arbitrary joint iid sequences remains open.

\subsection{Which direction carries the current?}
\label{sec:direction}

In Eq.~\eqref{eq:inv_sde}, set $Q = 1 - R^* R$, $P = 1 - R R^*$, and $Z = R Q$. It\^o's formula gives the exact instantaneous conductance drift $b_g$ and squared noise rate $\Gamma_g$:
\begin{align}
b_g &= -g^2 - I, & I &= \Tr(Q P^T), \nonumber \\
\Gamma_g &= 2\bigl[\Tr Q^2(1-Q) + J\bigr], \nonumber \\
J &= \RePart\Tr(Z\bar{Z}).
\label{eq:bg_Gamma}
\end{align}
A pure magnetic increment rotates the singular bases of $R$ without changing its transmission eigenvalues $T_i$ at that instant, altering the orientation that enters the next elastic scattering step. Consequently, substituting a continuous symmetry index into a purely radial DMPK diffusion fails to capture conditional evolution.

To see this explicitly, prepare a two-mode reflector $R = U\operatorname{diag}(\sqrt{1-T_1},\sqrt{1-T_2})$ padded by an opaque identity block, choosing $U$ as either the exchange matrix ($U_{12}=U_{21}=1$) or the signed exchange ($U_{12}=-U_{21}=1$), with diagonal entries zero. Both share the exact same transmission list and the exact same instantaneous loss $I = 2T_1 T_2$, yet have opposite orientation traces $J = \pm 2 T_1 T_2\sqrt{(1-T_1)(1-T_2)}$. Both configurations lie in the support of the shifted-wall diffusion (Supplemental Material, Part~I, \emph{Invariant transfer}, Sec.~1). Over a short future interval of scaled length $x$, the limiting field susceptibilities for either microscopic realization are (Supplemental Material, Part~I, \emph{Independent sites}, Sec.~8)
\begin{align}
\left.\partial_{m^2}\mathbb{E}g\right|_{m=0} &= \frac{I}{3}\,x^3 + O(x^4), \nonumber \\
\left.\partial_{m^2}\operatorname{Var}g\right|_{m=0} &= -\frac{2J}{3}\,x^3 + O(x^4).
\label{eq:suscept}
\end{align}
Thus the two prepared states show identical leading mean magnetoconductance but opposite-signed variance shifts.

Phase-sensitive reflection into reciprocal channels measures the transpose defect $d_{\mathrm{a}} = \|R - R^T\|_F^2/2$. In Eq.~\eqref{eq:inv_sde} with $k=n$, its exact drift is
\begin{equation}
b_{d_{\mathrm{a}}} = m^2 - \frac{m^2[n(g+d_{\mathrm{a}}) - g]}{n(n-1)}
- (2g + d_{\mathrm{a}} + 2)d_{\mathrm{a}}.
\label{eq:bda}
\end{equation}
At stationary unitary termination ($g=0$), this yields the exact field calibration $\mathbb{E}[d_{\mathrm{a}}^2 + (2+m^2/(n-1))d_{\mathrm{a}}] = m^2$, independent of any fit to transmitted power. Yet $d_{\mathrm{a}}$ alone is also insufficient to specify conditional transport: an orthogonal rotation in a pair of opaque channels creates $d_{\mathrm{a}}>0$ without affecting a separate transmitting channel, whereas rotating one axis onto the transmitting mode at fixed $d_{\mathrm{a}}$ reduces $I/T^2$ from $1$ to $\cos^2\theta$ (Supplemental Material, Part~I, \emph{Invariant transfer}, Sec.~3). The dynamically relevant directional variable is instead the normalized vector $e = y/\|y\|$ obtained by propagating a standard circular Gaussian vector $y$ by the inverse adjoint of the upper transfer block: $\log\|y\|^2$ differs from $\log g$ by a quantity with uniformly bounded moments, and its negative drift per unit $x$ is $1 + |e^T R e|^2 + O(g)$. At $M=0$ the overlap $|e^T R e|^2$ is attracted to $1$ on a lossless graph; at $M=\infty$ the diverging skew $d_{\mathrm{a}}$ damps it to $0$. This yields both endpoint typical slopes without assuming a single dominant channel, and weighting $\|y\|^{2p}$ by $0<p<1/2$ drives the strict intermediate-field proof of Theorem~\ref{thm:strict}.

\subsection{Proof mechanisms for open universality and saturation}
\label{sec:open_proof}

The proof of Theorem~\ref{thm:open} separates six mechanisms (Supplemental Material, Part~I, \emph{Invariant transfer}, \emph{Independent sites}, \emph{Angular relaxation and the radial entrance}, and \emph{Open transmission and the half-order pressure}).

\emph{Microscopic reduction.} In incoming-bond flux coordinates, the diagonal site insertion is a centered square-zero shear whose forward and backward amplitudes at layer $l$ are correlated. Averaging clean oscillations under the four-root exclusion retains opposite longitudinal gaps, yielding diagonal forward covariances and a single copy of diagonal backscattering (requiring only finite site variance). For the filtered strip~\eqref{eq:filtered_pot}, ordered intra-block commutators give a compact drift removable by reciprocal rotation, and averaging the fast forward motion solves the Poisson equation $\mathcal{L}v=c$ on the rotation group, yielding total boost power $nD_n$ and traceless Hermitian covariance $C_n$ in Eq.~\eqref{eq:filt_coords}.

\emph{Auxiliary-size selection ($k^{-1/3}$ bound).} In Eq.~\eqref{eq:inv_sde}, padding $R$ with an opaque identity block commutes with reciprocal evolution on congruence-invariant future observables. In a basis diagonalizing the symmetric part of $R$, the squared distance from the identity is at most $g+d_{\mathrm{a}}$. Replacing a uniformly chosen pair of axes in the magnetic generator by two fresh opaque axes rotated through $\pm\sqrt{2}\theta$ at rate $m^2/(8\theta^2)$ yields padding-independent derivative bounds on propagated tests. Because those tests are even in each diagonal reflection amplitude, a second-derivative bound controls changes by $\sum_i |T_i - \tilde{T}_i|$. Ordered comparison of reciprocal entrance lists up to time $y$ costs $O(1/(ky^2)+y)$, while suppressing the early field costs $O(m^2 y)$; optimizing at $y=k^{-1/3}$ gives Eq.~\eqref{eq:k_error}.

\emph{Independent sites without invariant frames.} Inserting a reciprocal Haar rotation at will would alter the iid scattering law~\eqref{eq:S_table}. Instead, we track the first three field variations in trace and matrix norms over short steps $\delta$, controlling discarded ranks by exterior powers of $Q$ and of the alternating form $R-R^T$. In a moving real frame tied to a lossless reciprocal reference, finite entering blocks evolve together with their first two variations: contractions between two factors relax to their angular expectations, while an isolated trace retains the imaginary current lag of Eq.~\eqref{eq:m_net}. The local error on smooth future tests is $O(\delta^{3/2})$ uniformly in the retained rank at bounded initial $g$; lifting the rank cutoff before refining $\delta$ identifies the iid limit with $G_M(X)$.

\emph{Metallic equations and broken endpoint.} Using the operator bound $\|S - dd^T/n\|_{\mathrm{op}} = O(1/n)$ on mode angles extends the angular kernel~\eqref{eq:W_kernel} to the next order in $b_g$ and $\Gamma_g$. Rescaling $x = Xv$ ($0<v\le 1$), the scaled trace $X(g+d_{\mathrm{a}})$ converges deterministically to $H(v) = z\coth(zv)$, while $XI\to i(v)$ and $XJ\to j(v)$ solve the closed differential system
\begin{equation}
i' = \frac{2}{v^2} - 2\!\left(H + \frac{1}{v}\right)i,
\qquad
j' = \frac{3}{2}i^2 - \left(2H + \frac{4}{v}\right)j.
\label{eq:metal_ode}
\end{equation}
Linear damping of $g-g_{\mathrm{cl}}$ leaves weight $v^2$ in the drift and $v^4$ in the bracket, whose integrals yield Eq.~\eqref{eq:metal}. At diverging mass ($m\to\infty$), reciprocal overlap on the transmitted subspace vanishes on every positive interval: via fast relaxation when $|w|/n\to 0$, and via a strict oscillatory-integral deficit when $|w|/n$ remains bounded away from zero. Ordered radial entrance comparisons (using Butz's strong DMPK solution~\cite{Butz2012} and controlling possible mass escape to arbitrarily small $T_i$) close both pure endpoints.

\emph{Long products and why the exponent saturates at $q=1/2$.} Joining two invariant segments with facing reflections $A,D$ through a reciprocal Haar frame $U$ introduces the return resolvent $G = (1 - z U A U^T D)^{-1}$ with $z=e^{i\phi}$. Scalar phase averaging bounds large entries, while two regularized resolvents control incident row norms and prevent angular-derivative cancellation, giving width-uniform log-join moment bounds and proving Eq.~\eqref{eq:clt} by subdivision. For high moments, set $\gamma = g_1 + g_2$ for two fixed strictly contracting lossless scatterers with bounded $\gamma + \|D - D^T\|_F^2 \le K$. Using the positive return kernel $P = G + G^* - 1$, analytic projection gives a lower first-moment bound on $Y = \|t_2 P U t_1\|_F/\sqrt{g_1 g_2}$, while the two flux factorizations $P = G(1-VV^*)G^* = G^*(1-V^*V)G$ (with $V=UAU^T D$) imply $\mathbb{E}_z g_{12}\le \min(g_1,g_2)$ and $\mathbb{E}Y^2\le 8/\gamma$, preventing the positive mass from concentrating on rarer spikes. This yields the width-independent transmission event (Supplemental Material, Part~I, \emph{Open transmission and the half-order pressure}, Eq.~(P9))
\begin{equation}
\Pr\!\left(g_{12} \ge c\,\frac{g_1 g_2}{\gamma^2}\right) \ge c'\gamma.
\label{eq:join_event}
\end{equation}
Tilting two independent half-wires of length $X/2$ by $g_i^{1/2}$ keeps facing conductances and skews bounded with positive probability; binning $\log g_i$ at unit resolution matches both halves at polynomial cost $O(1+X)$, where Eq.~\eqref{eq:join_event} gives $g_{12}\ge c$ on the event. Undoing both tilts yields
\begin{equation}
M_q(X) \ge \frac{c_{q,K}}{1+X}\,M_{1/2}(X/2)^2,
\qquad q \ge \frac{1}{2},\quad X \ge 2,
\label{eq:sat_ineq}
\end{equation}
for $M_q(X) = \mathbb{E}g_{n,m}(X)^q$ and $0\le m\le K$. Because a last-unit comparison and H\"older's inequality already pin the half-order rate to $L_*(M)=\lim_{p\uparrow 1/2}L_M(p)$, letting $X\to\infty$ in Eq.~\eqref{eq:sat_ineq} forces every $q\ge 1/2$ to saturate at $L_*(M)$ without assuming differentiability at $p=1/2$. At $M=\infty$, the vanishing left slope of $p(1-p)$ at $1/2$ gives saturation by a convex secant.

To transfer Eq.~\eqref{eq:loc_rates} to arbitrarily long iid wires without inserting an artificial random interface, we open a small adjustable port at the entrance of a length-$T$ iid block ($T\ge 1$) and compare outgoing-to-entering conductance ratio moments against fresh invariant moments: lower bounds hold for all $q>0$, upper bounds for $0<q<1/2$, with a block logarithmic cost bounded independently of $T$. Taking the joint limit at fixed $T$ before sending $T\to\infty$ proves Eq.~\eqref{eq:loc_rates} for iid disorder, using the pure broken comparator when $m\to\infty$.

\subsection{Simultaneous lattice limits, periodic twist, and field sweeps}
\label{sec:simul}

For bounded or Gaussian iid site energies, let $Z_* = 2 + n + x + x^{-1} + |w|$, and let $\Delta_*\le 1$ denote the smallest nonzero chord distance $|1-e^{i\omega}|$ for clean signed root gaps and sums of two gaps under the exact exclusions of Sec.~\ref{sec:model}. A sufficient simultaneous open lattice limit is
\begin{equation}
\lambda\,\Delta_*^{-1}\exp\!\bigl(Z_*^{C_*}\bigr) \longrightarrow 0
\label{eq:simul_lat}
\end{equation}
for a sufficiently large fixed constant $C_*$. Partial summation of oscillating phase terms controls smooth-test differences by $\|f\|_{C^4}e^{\mathrm{poly}(Z_*)}(\lambda+\lambda^2/\Delta_*)$, while a direct $L^2$ transfer-matrix bound $\mathbb{E}\|\mathcal{M}_L\|_F^2 \le 2n\exp[C' n x(1+|w|)]$ controls the negative log tail uniformly, transferring the open distributions, positive moment rates, large deviations, and $L^1$ log slope in Theorem~\ref{thm:open}. An analogous block-gap condition holds for the filtered strip. Neither asymptotic sequence supplies a finite-disorder numerical threshold, nor does it transfer the closed spectral weights of Sec.~\ref{sec:closed}.

Two distinct experimental protocols must be separated from the orbital crossover studied here. First, threading a periodic transverse boundary twist $\gamma$ per bond through a tube (in both sample and leads) produces a winding phase $n\gamma$ while leaving zero magnetic flux through every contractible plaquette~\cite{WenTube}. That problem has its own clean resonances, angular table, and joint twist statistics; holding $\gamma$ fixed during $\lambda\downarrow 0$ resolves a broken twist class even if $\gamma$ later approaches a reciprocal value as $n$ grows, whereas in Eq.~\eqref{eq:iid_coords} the orbital flux $b$ scales already inside the inner weak-disorder limit. The periodic Anderson model of Bachmann, Butz, and De Roeck~\cite{BBD2012} likewise illustrates the structural difference between site covariance and invariant covariance. Second, averaging an observable over a magnetic-field sweep on a single disordered wire with normalized weight $\nu(db)$ incurs sampling variance $\iint \operatorname{Cov}(f(g_b),f(g_{b'}))\,\nu(db)\nu(db')$ at common disorder, together with a systematic bias from the shift of the mean across symmetry classes; single-field distributions alone cannot determine whether a field sweep replaces an ensemble average.

\section{Closing the same wire: common open and closed exponent}
\label{sec:closed}

\subsection{The paired open and closed measurement}

Keep the iid strip~\eqref{eq:lattice} at the same energy $E$, transverse chain $T$, and orbital flux $b$, with site energies $v_{ly}$ either standard Gaussian or uniform on $[-\sqrt{3},\sqrt{3}]$. Choose two interior observation layers $l_0,l_1$ separated by scaled distance $X = (l_1 - l_0)/\xi$, leaving exterior lengths $l_-,l_+ \ge 4$ in units of $\xi$ outside the two probes; in this section $X$ always denotes probe separation, whereas $x_{\mathrm{op}}$ denotes the total length between leads. Independently at each outer end, append an integer number of ordinary disordered layers chosen uniformly from $\{0,1,\dots,\lfloor 1/\lambda\rfloor - 1\}$. Using the identical disorder realization and end positions:
\begin{itemize}
\item With ideal field-free leads attached at the two ends, measure the open conductance $g_{\mathrm{box}}$ across $x_{\mathrm{op}} = X + l_- + l_+ + o(1)$ (taking $l_-=l_+=4$ gives $x_{\mathrm{op}} = X + 8 + o(1)$).
\item Remove both leads and terminate the same wire at hard walls. For each normalized eigenstate $\psi_j$ of eigenvalue $E_j$, define its section weight $p_j(l) = \sum_{y=1}^n |\psi_j(l,y)|^2$, put $\bar{d} = \mu(d)$, $\Delta x = 1/\xi$, and $\varepsilon_j = \bar{d}(E_j - E)/\Delta x$, and measure the destination intensity density per unit scaled length
\begin{equation}
C_{\mathrm{lev}}(X) = \xi\,
\frac{\mathbb{E}\sum_j \chi(\varepsilon_j)\, p_j(l_0)\, p_j(l_1)}
     {\mathbb{E}\sum_j \chi(\varepsilon_j)\, p_j(l_0)}.
\label{eq:C_lev}
\end{equation}
\end{itemize}
Here $\chi\ge 0$ is a continuous compactly supported energy window with $\int \chi = 1$, and the expectations include the random end positions. The denominator weights each eigenstate in proportion to its intensity at $l_0$, and the identical level index $j$ is read at $l_1$; taking the ratio of ensemble expectations implements spectral weighting, distinct from averaging a per-sample ratio. The factor $\xi$ converts probability per layer to a density in $x$.

The order of limits is essential: resolve the discrete eigenvalues of the finite closed box first, then send $\lambda\downarrow 0$ at fixed scaled box, $n,w,\chi$ as in Eq.~\eqref{eq:iid_coords}, and then shrink the scaled window $\chi$ to zero at that width and geometry. The open reading $g_{\mathrm{box}}$ may use the same energy test or the reference energy $E$. To randomize the clean hard-wall phases through the extra end layers, we require rational independence of $1, k_1/\pi, \dots, k_n/\pi$ at each width $n$, stronger than the four-root exclusion of Sec.~\ref{sec:model} yet still removing only countably many energies. Every nonconstant Fourier character of the clean wall phases then averages to zero, producing independent uniform phase vectors on the full mode torus at both ends while costing vanishing scaled length, scattering, and orbital phase in the inner weak limit.

\begin{theorem}[Common open and closed exponent]
\label{thm:closed}
Under the paired preparation above, let $n,X\to\infty$ at arbitrary relative speeds (including $X = o(\log n)$) with $m\to M\in[0,\infty]$. For $l_- = l_+ = 4$,
\begin{equation}
-\frac{\log \mathbb{E}g_{\mathrm{box}}}{X}
\longrightarrow L_*(M) \longleftarrow
-\frac{\log C_{\mathrm{lev}}(X)}{X}.
\label{eq:common_rate}
\end{equation}
More generally, Eq.~\eqref{eq:common_rate} for $C_{\mathrm{lev}}(X)$ holds uniformly over arbitrarily growing exterior lengths $l_-,l_+\ge 4$, matching the open mean conductance of the central segment of length $X$; it matches the full-box open conductance $g_{\mathrm{box}}$ whenever $l_- + l_+ = o(X)$.
\end{theorem}

Equation~\eqref{eq:common_rate} equates exponential rates of ensemble averages, not sample-by-sample values, phases, or algebraic prefactors. The distinction between central and full-box open lengths is physically transparent: setting $l_- = l_+ = X$ gives full-box open decay exponent $3L_*(M)$ per central separation $X$, whereas the closed intensity correlation $C_{\mathrm{lev}}(X)$ between $l_0$ and $l_1$ still decays at rate $L_*(M)$. Together with Eq.~\eqref{eq:finite_open_err}, Theorem~\ref{thm:closed} means that finite-length open fractional moments predict the closed eigenstate tail length $\xi/L_*(M)$.

\subsection{Prescribed hard walls and energy resolution}

The randomized end layers in Theorem~\ref{thm:closed} can be eliminated entirely in favor of deterministic hard walls under either of two preparations (keeping only the open four-root exclusion of Sec.~\ref{sec:model}; Supplemental Material, Part~I, \emph{From open transmission to a single normalized level}, Sec.~9):
\begin{enumerate}
\item \emph{Narrow physical energy bin.} On a fixed deterministic box, take the weak-disorder limit against $H^{-1}\chi(\varepsilon/H)$ and then let $H\to\infty$ at fixed $n,X,l_\pm,w$ before widening and taking $X\to\infty$. In this iterated limit the physical energy bin shrinks as $H\Delta x/\bar{d}$ while the scaled bin grows, and both factors in Eq.~\eqref{eq:C_lev} still refer to the exact same eigenstate. Rational independence of the inverse speeds $d_i = (2\sin k_i)^{-1}$ suffices for nonoscillating section marks, whereas reading two specified single atomic layers requires rational independence of the $3n$ numbers $l_- d_i, X d_i, l_+ d_i$ (satisfied for $(l_-,l_+)\in[4,5]^2$ outside a countable union of lines, though equal exterior lengths fail this stronger condition).
\item \emph{Sharp scaled energy with deterministic walls.} Retain the shrinking scaled window at zero detuning. Because the first-row shift $\alpha j$ makes the forward diagonal covariance $S_d = n S / a$ strictly positive definite, an independent scalar diagonal Brownian motion of variance $\sigma_n^2 = (2\mathbf{1}^T S_d^{-1}\mathbf{1})^{-1}$ per unit $x$ splits off from the forward noise and supplies a wrapped Gaussian scalar phase over each exterior. Comparing numerator and denominator in Eq.~\eqref{eq:C_lev} separately with uniform scalar end phases incurs a logarithmic cost $O(1 + \sigma_n^{-2}/l_- + \sigma_n^{-2}/l_+)$, which is $o(X)$ whenever $\sigma_n^{-2}/l_\pm = o(X)$ (in particular, $\sigma_n^2 l_\pm \ge 1$ suffices). For fixed $E\ne 0$ in the open band, exact Chebyshev-polynomial inversion gives $\sigma_n^{-2} = \Theta(n^2)$. Consequently, with bounded exteriors this test requires $X/n^2\to\infty$; with adjustable exteriors it is compatible with the full-box open condition $l_- + l_+ = o(X)$ if and only if $n = o(X)$.
\end{enumerate}

In both preparations the bin averages a resolved single-eigenstate sum. By contrast, leaving a positive lifetime broadening $\eta_E>0$ in a product of Green functions allows distinct levels separated by $\Delta$ to contribute an integrated cross-term weight $4\eta_E^2/(\Delta^2 + 4\eta_E^2)$, already $1/2$ at $\Delta = 2\eta_E$. Resolving eigenvalues at finite volume first avoids any uniform lower bound on level spacings. For completeness, if width $n$ and signed field parameter $w$ are held fixed after the weak-disorder limit, the analogous open and closed averages share the fixed-width rate $L_{n,w}(1/2-)$ defined from the physical open moments of the site diffusion, with constants depending on $(n,w)$ (Supplemental Material, Part~I, \emph{From open transmission to a single normalized level}, Sec.~10).

\subsection{Proof mechanisms for a single normalized level}
\label{sec:closed_proof}

In the common-energy iid transfer diffusion (Supplemental Material, Part~I, \emph{From open transmission to a single normalized level}, Secs.~2--8), detuning to $E + \Delta x\,\varepsilon/\bar{d}$ adds $-i\varepsilon\operatorname{diag}(D,-D)\,dx/\bar{d}$ while keeping the disorder increments shared across all energies. At any cut, write $(a_+,a_-)$ for the two directional columns of a standing-wave solution. The flux norm $f = \|a_+\|^2 + \|a_-\|^2$ and physical norm density
\begin{equation}
h = \frac{a_+^* D a_+ + a_-^* D a_-}{\bar{d}}
\label{eq:phys_norm}
\end{equation}
are comparable up to fixed band-margin constants, and the global normalization is $\int h\,dz = 1$ over the entire closed box.

\emph{Level selection and interference marks.} For a standing wave with unit incident flux norm at a cut, let $h_{\mathrm{un}}$ denote Eq.~\eqref{eq:phys_norm} before global normalization. By the phase-derivative identity, the round-trip return eigenphase advances with detuning $\varepsilon$ at exact speed $\int h_{\mathrm{un}}\,dz$, while the normalized flux intensity at that cut equals $2/\int h_{\mathrm{un}}\,dz$. Their product is identically $2$: averaging over the scalar round-trip phase cancels the global normalization denominator and selects a uniform return eigenvector \emph{index} $j\in\{1,\dots,n\}$ in the flux-rooted law $\mathbb{E}_{a_0}$. On the full end tori, different modes rotate at speeds proportional to $d_i$, making the directional law independent of detuning, and converting from flux weight to physical mark $h$ costs bounded factors (at the root, the uniform-index mean of $h/f$ equals $(\Tr D + \Tr R^* D R)/(2n\bar{d}) = 1$ identically). At a single lattice layer, $\xi p_j(l)$ carries opposite-wave interference of the form $h + \RePart u$ with $|u|\le h$; averaging a common reciprocal phase multiplies both probe marks identically and maps their product to $h_0 h_X + \RePart(u_0\bar{u}_X)/2 \in [\tfrac{1}{2}, \tfrac{3}{2}] h_0 h_X$, leaving the exponential rate unchanged.

Up to bounded factors, Eq.~\eqref{eq:C_lev} reduces to
\begin{equation}
\mathbb{E}_0\!\left[\frac{Y_{X|0}}{\int Y_{z|0}\,dz}\right],
\qquad Y_{z|a_0} = \frac{f(z)}{f(a_0)},
\label{eq:flux_root}
\end{equation}
where moving the spectral root from $a_0$ to $z$ simply multiplies the measure $\mathbb{E}_{a_0}$ by $Y_{z|a_0}$. Connecting Eq.~\eqref{eq:flux_root} to the open moments of Theorem~\ref{thm:open} requires three mechanisms.

\emph{1. Width-uniform projection without an invariant frame.} A fixed rank-one intensity form $F = n a a^*$ has mean trace $Z = \Tr F / n = 1$, yet a uniform eigenvector index $v_j$ in a fixed basis can yield $\mathbb{E}_j \sqrt{v_j^* F v_j} = n^{-1/2}$, losing an exponential factor whenever $\log n\asymp X$. Instead, we propagate the spectral root one unit of actual iid wire into the left exterior, where the inverse incident map $\mathcal{T}$ transforms the form by $\|\mathcal{T}e\|^2$. Because $\mathcal{T}\mathcal{T}^*$ is a matrix martingale, choosing an adaptive scalar cutoff $\zeta$ that cancels the drift of $\log\det(1+\zeta\mathcal{T}\mathcal{T}^*)$ controls the mass of any prescribed direction above $\zeta$ under the actual anisotropic site rates~\eqref{eq:S_table}. This yields width- and field-uniform moment bounds on $n|v^* v_j|^2$ for any fixed unit vector $v$, implying $\mathbb{E}_{L,j}\sqrt{v_j^* F v_j} \ge c\sqrt{Z}$.

\emph{2. Conditional propagation via vanishing leakage.} To propagate an arbitrary positive incident form $F\ge 0$ ($\Tr F = 1$) across a fresh segment, open a unitary reflection $R$ slightly to $R(1 - eF)^{1/2}$. As $e\downarrow 0$, the resulting transmission divided by $e$ equals the propagated trace of $F$. Because the iid block-ratio estimates of Sec.~\ref{sec:open_proof} hold uniformly in the initial opening $e$, letting $e\downarrow 0$ before iterating establishes the conditional continuation rate $L_M(p)$ for every incident form $F$ ($0<p<1/2$), conditional on the entire exterior beyond the cut. Re-rooting immediately gives the ratio-moment exponent $L_M(\min(p,1-p))$ for all $0<p<1$.

\emph{3. Same-index pairing and norm control.} A state carrying large intensities at both $0$ and $X$ can dip in between, so we root at the midpoint $s = X/2$ and set $A_1 = f(0)/f(s)$ and $B_1 = f(X)/f(s)$. Conditional on the right half, re-rooting to $0$ and applying Jensen's inequality under weight $A_1^{r-1}$ shows that both the identity and the form reading $X$ incur the same conditional continuation cost, yielding for $1/2<r,t<1$
\begin{equation}
\mathbb{E}_s\!\bigl(A_1^r B_1^t\bigr)
= \exp\bigl\{-\bigl[L_M(1-r) + L_M(1-t)\bigr]s + o(s)\bigr\}.
\label{eq:midpoint_pair}
\end{equation}
A companion upper estimate bounds a small positive power of each half's integrated norm relative to its own probe endpoint, ensuring that the weight carrying Eq.~\eqref{eq:midpoint_pair} is not defeated by an exponentially higher peak elsewhere in the box or in the exteriors. Choosing $r = t = 1 - p$ at any differentiability point $p<1/2$ of the concave function $L_M$ and tilting the midpoint measure by $A_1^r B_1^r$ concentrates the log gains at both ends at $L_M'(p)$ per half-length; undoing the tilt costs at most $(1/2 - p)L_M'(p)$, which vanishes as $p\uparrow 1/2$ even if $L_M$ has a cusp at $1/2$. This establishes the lower bound on Eq.~\eqref{eq:flux_root} independently of the open matching inequality~\eqref{eq:sat_ineq}, while the upper bound follows directly from $Y_{X|0}/\int Y_{z|0}\,dz \le C Y_{X|0}^{p}$ integrated over a unit window around $X$ and sending $p\uparrow 1/2$.

\section{Strict intermediate-field rate, strong-field asymptotics, and numerical checks}
\label{sec:strict}

\subsection{Strict interior bounds and $1/M$ approach}

Theorems~\ref{thm:open} and~\ref{thm:closed} show that open mean conductance and closed eigenstate tails share the continuous rate $\gamma(M) = L_*(M)$ connecting $\gamma(0)=1/2$ to $\gamma(\infty)=1/4$. By itself, continuity would still allow a flat plateau at either endpoint. The next theorem rules out any flat interval and determines the exact strong-field scaling (Supplemental Material, Part~I, \emph{From open transmission to a single normalized level}, Sec.~11).

\begin{theorem}[Strict interior rate and strong-field approach]
\label{thm:strict}
In the coordinates~\eqref{eq:iid_coords}, let $\gamma(M) = L_*(M)$ denote the common open and closed rate of Theorem~\ref{thm:closed}. Then
\begin{align}
\gamma(0) &= \frac{1}{2}, \qquad \gamma(\infty) = \frac{1}{4}, \nonumber \\
\frac{1}{4} &< \gamma(M) < \frac{1}{2} \qquad (0 < M < \infty).
\label{eq:strict_interior}
\end{align}
Moreover, there exist absolute constants $c,C>0$ such that for all $0<M<\infty$ and $0<p<1/2$ (and hence at $p\uparrow 1/2$),
\begin{align}
\frac{c}{1+M} &\le \frac{L_M(p)}{p(1-p)} - 1 \nonumber \\
&\le \min\!\left\{\frac{C}{1+M},\, 1 - \frac{c M^2}{(1+M)^2}\right\}.
\label{eq:quant_rate}
\end{align}
In particular, $\gamma(M) - 1/4 = \Theta(1/M)$ as $M\to\infty$. At $M=1$,
\begin{equation}
\frac{5}{16} < \gamma(1) < \frac{1}{2} - \frac{1}{315}.
\label{eq:M1_enclosure}
\end{equation}
\end{theorem}

The physical consequence is sharp: in the ballistic strip, any positive extra tail of rate $1/4$ at a finite nonzero mass $M$ would dominate Eq.~\eqref{eq:C_lev} at large $X$, contradicting Eq.~\eqref{eq:strict_interior}. At the same time, turning on any finite $M>0$ immediately lowers $\gamma(M)$ strictly below $1/2$ by at least $c M^2/[4(1+M)^2]$.

\subsection{Angular balance proof mechanism}

Work in the invariant reference process~\eqref{eq:inv_sde} at auxiliary dimension $N\ge 2$, finite mass $M$, and $0<p<1/2$, writing $\epsilon = M^2/[N(N-1)]$. Let $R$ be a lossless unitary graph, $y_t$ a transported dual unit row written as a column, $D_0 = \|y_t\|^2$, and $e = y_t/\sqrt{D_0}$. Track the three scalar variables
\begin{equation}
h = \frac{1}{2}\|R - R^T\|_F^2, \qquad
q = |e^T R e|^2, \qquad
b_2 = e^* \bar{R} R e,
\label{eq:hqb2}
\end{equation}
which satisfy $|b_2 - q|\le 1 - q$. Under the generator $\mathcal{L}$ of Eq.~\eqref{eq:inv_sde}, the row norm obeys $\mathcal{L}D_0^p = -\theta(1+q)D_0^p$ and $\Gamma(\log D_0, \log D_0) = 2(1+q)$ with $\theta = p(1-p)$. Since $\mathbb{E}D_0^p$ decays at the reference open pressure $\Lambda_{N,M}(p)$ (Supplemental Material, Part~I, \emph{Open transmission and the half-order pressure}, Eq.~(P3)), any long-time subsequential limit $\langle\cdot\rangle$ of the normalized occupation measure weighted by $e^{\Lambda_{N,M}(p)t} D_0^p\,dt\,d\mathbf{P}$ satisfies the exact balance identities
\begin{equation}
\Lambda_{N,M}(p) = \theta(1 + \bar{q}), \qquad
\langle\mathcal{L}_p f\rangle = \theta\bigl\langle(q - \bar{q})f\bigr\rangle,
\label{eq:occ_balance}
\end{equation}
where $\bar{q} = \langle q\rangle$ and $\mathcal{L}_p f = \mathcal{L}f + p\Gamma(\log D_0, f)$ is the $p$-tilted angular generator.

Exact It\^o contraction gives the two coupled scalar drifts:
\begin{align}
\mathcal{L}h &= M^2 - h^2 - (2 + N\epsilon)h, \nonumber \\
\mathcal{L}_p q &= -2hq + F_p(q,b_2) + \epsilon(1 - Nq),
\label{eq:hq_drifts}
\end{align}
with $\Gamma(h,h)\le C(h^2 + \epsilon h)$, $|\Gamma(h,\log D_0)|\le Ch$, and
\begin{align}
F_p(q,b_2) &= 2 + 2|b_2|^2 + 4(p-2)q(1+\RePart b_2) \nonumber \\
&\quad + (6-4p)q(1+q),
\label{eq:Fp_def}
\end{align}
which obeys the uniform bounds $2 - Cq \le F_p \le C(1-q)$ for $0<p<1/2$. Notice the balance: $h$ receives magnetic injection $M^2$ and quadratic damping $-h^2$, whereas $q$ experiences damping $-2hq$ from the skew and a positive restoring source $F_p\ge 2 - Cq$ near $q=0$.

Applying Eq.~\eqref{eq:occ_balance} to $h$ and $h^2$ for $N\ge 2+M^2$ yields $H_2 = \langle h^2\rangle \le C(1+M)H_1$ and $c M^2/(1+M) \le H_1 = \langle h\rangle \le C(1+M)$. Substituting Eq.~\eqref{eq:hq_drifts} into Eq.~\eqref{eq:occ_balance} at $f=q$ gives $2\langle hq\rangle = \langle F_p\rangle + \epsilon(1-N\bar{q}) - \theta\operatorname{Var}(q)$, forcing both $1-\bar{q}\ge c M^2/(1+M)^2$ and a uniform lower bound on $\bar{q}$ at bounded $M$. At large $M$, testing Eq.~\eqref{eq:occ_balance} with $f=(h-M)^2$ gives $\langle(h-M)^2\rangle \le CM$, hence $|\langle hq\rangle - M\bar{q}| \le C\sqrt{M\bar{q}}$, pinning $M\bar{q}$ between absolute constants uniformly in $N$ and $p$. Sending $N\to\infty$ and then $p\uparrow 1/2$ yields Eq.~\eqref{eq:quant_rate}.

At $M=1$, tracking sharp constants via the skew-matrix singular-value bound $\|R - R^T\|_{\mathrm{op}}^2 \le h$ yields $\Gamma(h,h)\le 8h^2$ and $|\Gamma(h,\log D_0)|\le 4h$, giving $H_2 \le 4/3$, $H_2 \le (9/2)H_1$, $H_1 \ge 4/35$, and $2 - 2q - q^2/2 \le F_{1/2} \le 4(1-q)$ in the $N\to\infty, p\uparrow 1/2$ limit. These inequalities force $\bar{q} > 1/4$ and $1 - \bar{q} > H_1/9 \ge 4/315$, proving Eq.~\eqref{eq:M1_enclosure}. As an exact algebraic verification of Eq.~\eqref{eq:hq_drifts}--\eqref{eq:Fp_def}, direct symbolic expansion along all ten real noise axes for the two-channel point $R = \frac{1}{5}\begin{pmatrix}3 & 4i\\ 4 & -3i\end{pmatrix}$, $y_0 = \frac{1}{5}(3,4i)^T$, $M=1$, $p=1/2$ yields $\mathcal{L}_p q = -158984433/488281250$, matching Eq.~\eqref{eq:Fp_def} identically; omitting the imaginary part $\ImPart b_2 = -176/625$ shifts the drift by $-2(176/625)^2$.

\subsection{Quantitative calibration and paired numerical checks}
\label{sec:numerics}

To connect the dimensionless mass $m$ directly to physical lattice parameters without fitting any decay length at nonzero field, we evaluate Eqs.~\eqref{eq:mode_params}, \eqref{eq:continuum_dc}, and \eqref{eq:m_net} at $j=0.4$, $\alpha=0.7$, and $E=\pi/3$ (a transcendental energy avoiding four-root resonances; Supplemental Material, Part~I, \emph{Mode calibration and paired transmission calculations}, Secs.~1--2). In the continuum angular limit, $a = 0.458264$, $2s_c = 0.7489784808\dots$, $mx = 0.748978|b|L$, and $m^2/w^2 = 2.671207$. Thus $m=1$ occurs at physical flux $|b|\xi = 1/(2s_c)$, i.e., $|B| \simeq \Phi_0/(2\pi a_x a_y \cdot 0.748978\,\xi)$, whereas the geometric phase around a localization rectangle grows as $2.182\,n|w|$. At $n=1024$, the direct injection coefficient $m_{\mathrm{direct}}^2/w^2 = 2.680018$ is reduced by the imaginary-current feedback $0.012845$ to the net coefficient $m^2/w^2 = 2.667173$. Two completely independent computations---bisection on the standing-wave phase equation with positive-kernel iteration, and direct tridiagonal eigensolvers with rational Stieltjes factorization of Eq.~\eqref{eq:W_kernel}---agree on the net coefficient to $5\times 10^{-12}$, while the symmetric-wall control ($\alpha=0$, $n=64$) gives a null value $<10^{-23}$. The $0.0040345$ offset from the continuum value is a finite-width effect.

Separately, Table~\ref{tab:cayley} reports 512 paired four-channel trajectories of Eq.~\eqref{eq:inv_sde} integrated by a flux-preserving Cayley step (256 steps per unit $x$) at $X=1.5$, sharing the underlying noise across $m=0,2,9$ (Supplemental Material, Part~I, \emph{Mode calibration and paired transmission calculations}, Secs.~3--4). At $X=1.5$, the paired increases of $\mathbb{E}g$ over $m=0$ are $0.04777\pm 0.00697$ ($m=2$) and $0.12734\pm 0.01655$ ($m=9$). An independent split-exponential solver on the same base increments, refined to 1024 steps per unit, gives $0.04790\pm 0.00759$ and $0.12459\pm 0.01665$. At the shorter length $X=0.5$ and $m=9$, however, the paired shift drops from $0.12993$ (Cayley, 256 steps) to $0.11843$ (split exponential, 256 steps) and $0.11705$ (split exponential, 1024 steps), showing a between-scheme discrepancy exceeding the subsequent refinement change. Similarly, in the tilted two-mode angular-rate simulation of Part~II (Supplemental Material, Part~II, Appendix~N, Secs.~1--2) at field coefficient $b_{\mathrm{t}}=3$ and order $p=1/2$ over $1024$ paired paths of length $12$, refining from $64$ to $128$ steps per unit still shifts the estimated rate by $0.00075392\pm 0.00013650$ ($>5.5$ paired standard errors). These finite-duration checks confirm the scale and sign of ordinary magnetoconductance shifts while illustrating why our asymptotic tail exponents rely on exact analytic inequalities rather than numerical extrapolation.

\begin{table}[t]
\caption{Paired four-channel Cayley simulations of Eq.~\eqref{eq:inv_sde} at $X=1.5$ (512 paths, 256 steps per unit length), showing one sampling standard error.}
\label{tab:cayley}
\begin{ruledtabular}
\begin{tabular}{rcccc}
$m$ & Mean $g$ & Median $g$ & Mean $-\log g$ & Mean $d_{\mathrm{a}}$ \\
\hline
$0$ & $0.282\pm 0.012$ & $0.183$ & $1.848\pm 0.055$ & $0$ \\
$2$ & $0.330\pm 0.012$ & $0.229$ & $1.578\pm 0.049$ & $0.751\pm 0.026$ \\
$9$ & $0.409\pm 0.012$ & $0.343$ & $1.215\pm 0.040$ & $2.218\pm 0.040$ \\
\end{tabular}
\end{ruledtabular}
\end{table}

\section{The Kolesnikov--Efetov projected theory: excluding a weak-field slow tail}
\label{sec:ke}

\subsection{Transverse diffusion projection and the two-scale prediction}

The Anderson strip of Secs.~\ref{sec:model}--\ref{sec:strict} resolves transverse standing waves before widening, keeping transverse motion ballistic between scattering events. Kolesnikov and Efetov~\cite{KE1999,KE2000} studied a distinct regime: a thick disordered wire in which transverse diffusion equilibrates nonconstant transverse modes on scales much shorter than the longitudinal localization length $\xi = 2\pi\nu S D = L_{\mathrm{cu}} = 2L_{\mathrm{co}}$. Here $\nu$ is the single-spin bulk density of states per volume and energy, $S$ is the cross-sectional area, $D$ is the longitudinal diffusion constant ($\hbar=1$ in dynamics, restoring $\Phi_0$ in magnetic phases), and $L_{\mathrm{co}}, L_{\mathrm{cu}}$ are the pure orthogonal and unitary localization lengths in KE~\cite{KE2000}.

Writing $I_\alpha(r)$ for the cross-section-integrated probability density of a normalized eigenstate in an isolated wire, define the dimensionless separation $s$ and the transversely diffusive magnetic field parameter $X_{\mathrm{KE}}$ (denoted simply by $X$ in Supplemental Material, Part~II, Appendix~K and Appendix~G) by
\begin{equation}
s = \frac{r' - r}{\xi}, \qquad
X_{\mathrm{KE}} = \frac{2\pi |H|\xi}{\Phi_0}\sqrt{\operatorname{Var}_S y},
\label{eq:ke_coords}
\end{equation}
where $\sqrt{\operatorname{Var}_S y}$ is the cross-sectional rms width ($W/\sqrt{12}$ for a strip of width $W$, $W/4$ for a round wire of diameter $W$). As stressed in Sec.~\ref{sec:model}, holding $X_{\mathrm{KE}}$ fixed while widening drives the ballistic-strip mass $m$ of Eq.~\eqref{eq:iid_coords} to zero; the two models correspond to opposite orders of transverse transport and distinct field calibrations.

In the homogeneous bulk, the order-one eigenstate correlation measure of KE~\cite{KE2000} is
\begin{equation}
C_{X_{\mathrm{KE}}}(ds) = \frac{\xi}{\nu S}\,
\mathbb{E}\sum_\alpha \delta(E - E_\alpha)\,
I_\alpha(r)\,I_\alpha(r + \xi s)\,ds,
\label{eq:ke_corr}
\end{equation}
which has unit total mass and weights an eigenstate by its local spectral intensity at $r$ while reading its normalized intensity at $r + \xi s$. In their original Letter~\cite{KE1999} and long paper~\cite{KE2000} (revising the prefactor from $\log^2(1/X_{\mathrm{KE}})$ to a single logarithm), KE predicted that at $X_{\mathrm{KE}}\ll 1$ two exponentials coexist in this same average:
\begin{equation}
\frac{dC_{X_{\mathrm{KE}}}}{ds} \sim |s|^{-3/2}
\Bigl[e^{-|s|/2} + c_1 X_{\mathrm{KE}}^2 \log(1/X_{\mathrm{KE}})\, e^{-|s|/4}\Bigr],
\label{eq:ke_claim}
\end{equation}
with $c_1>0$. At any fixed small nonzero $X_{\mathrm{KE}}$, the second term would eventually dominate the far tail. Neither typical samples nor taking $X_{\mathrm{KE}}\to 0$ at fixed wire length can test Eq.~\eqref{eq:ke_claim}.

Projecting KE's diffusion action in the centered London gauge $A_r = H(y - \bar{y})$ onto the uniform transverse mode yields a one-dimensional nonlinear sigma model for the eight-dimensional orthogonal supersymmetric matrix field $Q$ ($Q^2=1$) with retarded-advanced grading $\Lambda$ and time-reversal charge matrix $\tau$ ($\tau = \pm 1$). In units $x = r/\xi$ with scaled positive line width $\mu = \pi\nu S\xi\eta$ and supertrace $\mathrm{str} = \tr_B - \tr_F$, the convergent action and measured window correlation for intervals $A,B$ are (Supplemental Material, Part~II, Appendix~K, Secs.~2 and 4.3)
\begin{align}
\mathcal{S}[Q] &= \int dx\biggl[
-\frac{1}{16}\mathrm{str}\,\dot{Q}^2
+ \frac{\mu}{2}\mathrm{str}\,\Lambda Q \nonumber \\
&\qquad\qquad + \frac{X_{\mathrm{KE}}^2}{16}\mathrm{str}\,[Q,\tau]^2
\biggr], \nonumber \\
\mathcal{C}_{X_{\mathrm{KE}},\mu}(A,B) &= -\mu\int_A dx_1 \int_B dx_2 \nonumber \\
&\quad \times \bigl\langle Q_{++}^{AR}(x_1)\, Q_{++}^{RA}(x_2) \bigr\rangle_{\mathcal{S}},
\label{eq:ke_action}
\end{align}
where $Q_{++}^{AR}, Q_{++}^{RA}$ are commuting entries of the same charge in opposite retarded-advanced directions, free ends carry boundary function $1$, and both exterior segments evolve with the full action $\mathcal{S}[Q]$.

Checking signs and normalizations directly on a single level and from the covariant diffusion denominator fixes every coefficient in Eq.~\eqref{eq:ke_action}: for $E_R = E+i\eta$, $E_A = E-i\eta$, the printed frequency $\omega = E_A - E_R = -2i\eta$ gives $\int (t^2+\eta^2)^{-1}dt = \pi/\eta = -2\pi i/\omega$ (so a positive density uses $-2\pi i/\omega$ in this order, with $|\tilde{\omega}| = 2\mu$), while the minus sign in $\mathcal{C}_{X_{\mathrm{KE}},\mu}$ arises separately from the advanced bosonic metric. Similarly, the cooperon relaxation rate $4D X_{\mathrm{KE}}^2/\xi^2$ and pure-class lengths fix the commutator and kinetic coefficients independently of conflicting factors appearing if KE~\cite{KE2000} Eqs.~(15) and~(17) are combined literally with the same trace; in any event, a fixed finite rescaling of $X_{\mathrm{KE}}$ cannot alter a weak-field exclusion.

\subsection{Exponential moment theorem near zero field}

\begin{theorem}[Closed density exponential moment in the KE projected theory]
\label{thm:ke}
In the full one-dimensional transverse-constant-mode supersymmetric theory~\eqref{eq:ke_action}, send the two exterior wire lengths independently to infinity at fixed positive scaled line width $\mu>0$, and then send $\mu\downarrow 0$ (including the regime $\mu/X_{\mathrm{KE}}^2\to 0$). Then for every $0 < c < 1/2$, there exists $X_c > 0$ such that
\begin{equation}
\sup_{|X_{\mathrm{KE}}| < X_c}
\int_{\mathbb{R}} e^{c|s|}\, C_{X_{\mathrm{KE}}}(ds) < \infty.
\label{eq:ke_exp_moment}
\end{equation}
Consequently, for $|X_{\mathrm{KE}}| < X_c$, the Fourier transform of the spatial measure $C_{X_{\mathrm{KE}}}$ is analytic at $\kappa = i/4$, ruling out a positive tail of the form~\eqref{eq:ke_claim} for any nonzero coefficient $c_1$. Moreover, along every joint sequence with $X_{\mathrm{KE}}\to 0$, $\mu\downarrow 0$, and window separation $d\to\infty$, the negative logarithmic decay rate of $\mathcal{C}_{X_{\mathrm{KE}},\mu}(A,B)$ between fixed nonzero windows has lower limit at least $1/2$.
\end{theorem}

Theorem~\ref{thm:ke} establishes a one-sided exponential moment bound in a neighborhood of zero field within KE's own model and order of limits; unlike Theorems~\ref{thm:closed}--\ref{thm:strict} for the ballistic lattice strip, it does not construct a full crossover curve at finite $X_{\mathrm{KE}}$. Removing absorption first in the same projected theory also gives separate lower bounds on the two open transmission decay rates (Supplemental Material, Part~II, Appendix~K, Sec.~7):
\begin{equation}
\liminf_{\substack{l\to\infty \\ X_{\mathrm{KE}}\to 0}}
\left(-\frac{\log\mathbb{E}g}{l}\right) \ge \frac{1}{2},
\qquad
\liminf_{\substack{l\to\infty \\ X_{\mathrm{KE}}\to 0}}
\left(-\frac{\mathbb{E}\log g}{l}\right) \ge 2,
\label{eq:ke_open}
\end{equation}
independently excluding the unitary values $1/4$ and $1$ in the weak-field open problem.

\subsection{Proof mechanisms: line-width cancellation, removable seams, and bulk pole selection}
\label{sec:ke_proof}

The proof of Theorem~\ref{thm:ke} (Supplemental Material, Part~II, Appendix~K and Appendix~G) is completely self-contained and uses none of the lattice-wire inputs of Part~I. It proceeds in four steps.

\emph{1. Canceling the line width before any limit.} For a finite self-adjoint Hamiltonian $H_{\mathrm{wire}}$ and resolvent $G = (E + i\eta - H_{\mathrm{wire}})^{-1}$, attach a loss port of strength $\sqrt{2\eta}$ to every orbital so that $1 - 2i\eta G$ is unitary. Between disjoint observation regions $A$ and $B$,
\begin{equation}
\frac{\eta}{\pi}\,\mathbb{E}\|G_{BA}\|_F^2 = \frac{\mathbb{E}g_{BA}}{4\pi\eta},
\label{eq:loss_dilation}
\end{equation}
where $g_{BA}$ is the current transmitted from the loss ports in $A$ to those in $B$ (subtracting the prompt identity block on overlaps). Cut the wire twice between $A$ and $B$. At the first cut, let $a$ emit from $A$ to the cut, $b$ collect from the cut into $B$, and $C$ be the round-trip contraction; current conservation gives $aa^*\le 1 - CC^*$ and $b^*b\le 1 - C^*C$. Averaging an independent uniform reciprocal round-trip phase $\phi$ telescopes in either order:
\begin{equation}
\mathbb{E}_\phi\, g_{BA}
= \sum_{j\ge 0} \|b C^j a\|_F^2
\le \min\bigl(\|a\|_F^2, \|b\|_F^2\bigr).
\label{eq:telescope}
\end{equation}
Interpolating $\min(u,v) \le u^{1-p} v^p$ ($0<p<1/2$) and applying the fractional phase inequality
\begin{equation}
\mathbb{E}_\theta \|L(1 - e^{i\theta}D)^{-1} R\|_F^{2p}
\le A_p \|L\|_F^{2p}\|R\|_F^{2p},
\label{eq:phase_ineq}
\end{equation}
with $A_p = 4^{1-2p} 2^{2p}/[\cos(\pi p)\Gamma(1+p)^2]$, \emph{only at the second cut} bounds $\mathbb{E}g_{BA}$ by $A_p (\mathbb{E}\|a\|_F^2)^{1-p}(\mathbb{E}\|b_0\|_F^2)^p \mathbb{E}\|t\|_F^{2p}$ for independent blocks. By the Ward identity $-\ImPart G = G^*(\eta + \Gamma_{\mathrm{cut}}/2)G$, the two exterior emission and collection means are bounded by $4\pi\eta\nu_A$ and $4\pi\eta\nu_B$, where $\nu_A,\nu_B$ are the integrated local densities of states. Because $(1-p)+p = 1$, the entire denominator $4\pi\eta$ in Eq.~\eqref{eq:loss_dilation} cancels exactly before taking any limit in width, exterior length, or $\eta$. Applying fractional bounds at both cuts would instead leave a divergent factor $\eta^{2p-1}$.

\emph{2. Positive representation with removable seams and uniform-field array.} To deploy Eq.~\eqref{eq:telescope} inside the continuum supersymmetric action~\eqref{eq:ke_action} without altering the closed measurement, we discretize Eq.~\eqref{eq:ke_action} via real Gaussian random-matrix grains with an auxiliary magnetic covariance matching the commutator term, and apply orthogonal superbosonization~\cite{Sommers2007,LSZ2007} together with Chernoff semigroup approximation~\cite{Chernoff1968,Butko2019} in Hilbert coefficient norms (retaining the full compact, noncompact, and Grassmann orbit at fixed $\mu>0$ with no radial truncation or small-$X_{\mathrm{KE}}$ expansion). At a cut with $k$ matched port coordinates on each side, reconnecting the two banks by a reciprocal phase $e^{i\chi}$ in \emph{both} travel directions adds $d = -\cot\chi$ on the diagonal and $f = -\csc\chi$ off the diagonal of the inverse port matrix. Without commuting $Q$ and $Q'$, the exact algebraic factorization
\begin{equation}
(d + iQ)(d + iQ') - f^2 = (id - Q)(Q + Q')
\label{eq:seam_alg}
\end{equation}
has $\operatorname{sdet}(id - Q) = 1$ because $Q$ is conjugate to $\Lambda$, leaving $\operatorname{sdet}^{-k/2}(1 + QQ')$ identically independent of $\chi$ and converging to the identity operator as $k\to\infty$. Thus the cut introduces neither an internal reservoir nor any extra eigenstate norm.

Independently, an $R$-row rectangular array of real GOE grains of size $M$ with longitudinal Peierls phases $\alpha_j = 2\pi H h\xi y_j/\Phi_0$ at longitudinal spacing $h\xi$ and transverse hopping variance $v_y^2/M^2$ realizes the exact same projected action~\eqref{eq:ke_action} with a single uniform orbital field (no random imaginary hopping) in the ordered limit $M\to\infty$, $v_y^2\to\infty$, $h\downarrow 0$, followed by removing the finitely many auxiliary cuts (Supplemental Material, Part~II, Appendix~G, Sec.~1). After transverse equilibration, the longitudinal link traces $\mathrm{str}\,QQ'$ and $\mathrm{str}\,Q\tau Q'\tau$ carry weights $1 - q_h$ and $q_h = \langle\sin^2\alpha_j\rangle = h^2 X_{\mathrm{KE}}^2 + O(h^4)$, with large-radius error controlled uniformly.

\emph{3. Finite-block Mellin criterion and strict zero-field margin.} For an open block of length $a$ with reflection $r$ at its illuminated lead, let $T_i$ be the eigenvalues of $1 - r^* r$, so $g_{\mathrm{all}} = \sum_i T_i = u + v$ sums through-transmission $u$ and internal absorption $v$. A charge-preserving terminal boost generates $\mathcal{F}(z) = \prod_i(1 + z T_i)^{-1}$, and its Mellin transform
\begin{equation}
B_p = \frac{p}{\Gamma(1-p)\Gamma(1+p)}
\int_0^\infty \bigl[1 - \mathcal{F}(z)\bigr] z^{-1-p}\,dz
\label{eq:mellin_Bp}
\end{equation}
satisfies $u^p \le g_{\mathrm{all}}^p \le B_p \le (u^p + v^p)/\Gamma(1+p)$ with mean $\mathcal{B}_p(a; X_{\mathrm{KE}}, \mu) = \mathbb{E}B_p$ continuous at every finite $(X_0,0)$. Repeating $j$ independent blocks between $A$ and $B$ turns Eq.~\eqref{eq:telescope} into the exterior-independent bound
\begin{equation}
0 \le \mathcal{C}_{X_{\mathrm{KE}},\mu}(A,B)
\le |A|^{1-p}|B|^p \prod_{i=1}^j A_p \mathcal{B}_p(a_i; X_{\mathrm{KE}}, \mu).
\label{eq:block_prod}
\end{equation}
At $X_{\mathrm{KE}} = \mu = 0$ \emph{only}, the Brouwer--Frahm equivalence between the one-dimensional sigma model and the DMPK equation~\cite{BF1995} together with a shape-$1/2$ Gamma test of the reciprocal transmission generator yields
\begin{equation}
\mathcal{B}_p(a;0,0) \le
\frac{2^{-p}\sqrt{\pi}}{\Gamma(p+1/2)\Gamma(1+p)}\,
e^{-2p(1-p)(a-1)},\; a\ge 1.
\label{eq:bf_bound}
\end{equation}
At $p=1/4$ and $a=24$, this gives $A_p \mathcal{B}_p(24;0,0) \le 0.00117312 < e^{-24/4} = 0.00247875$ (ratio $0.47327$, rigorously $<0.743$ from an elementary bound on $\Gamma(5/4)$). More generally, for any $0 < c < \gamma < 1/2$, choosing $p<1/2$ with $2p(1-p) > \gamma$ and a fixed large $a$ makes $A_p\mathcal{B}_p(a; X_{\mathrm{KE}}, \mu) \le \rho_* < e^{-\gamma a}$ throughout a neighborhood of $(0,0)$. Iterating Eq.~\eqref{eq:block_prod} then gives the uniform exponential bound
\begin{equation}
\mathcal{C}_{X_{\mathrm{KE}},\mu}(A,B)
\le e^{2\gamma a} |A|^{1-p}|B|^p\, e^{-\gamma d},
\label{eq:ke_uniform_tail}
\end{equation}
for window separation $d = \operatorname{dist}(A,B) > a$, uniformly in both exterior lengths and in small $\mu>0$.

\emph{4. Ordinary bulk limit before spectral selection.} At fixed small $\mu>0$, compare any two exterior extensions beyond $m$ blocks of length $a$ and a terminal piece $d_0>0$ to the right of both probes. Subtracting the matched-face amplitude isolates the wave reflected from that face; applying Eq.~\eqref{eq:telescope}, the reverse triangle inequality on disorder norms, and Fatou's lemma gives the square-root Cauchy estimate (Supplemental Material, Part~II, Appendix~G, Eq.~(C1))
\begin{equation}
\Bigl|\sqrt{\mathcal{C}^{(1)}} - \sqrt{\mathcal{C}^{(2)}}\Bigr|^2
\le (4|A|)^{1-p} C_0^p\, \mu^{-p}\, \rho_*^m,
\label{eq:bulk_cauchy}
\end{equation}
where $C_0$ is the mean all-escape trace on $d_0$. Changing the right end and then the left end establishes the ordinary translation-invariant bulk limit on all rectangles (including diagonals) as $m\to\infty$ at fixed $\mu>0$; the $\mu^{-p}$ factor is harmless at this stage. Next, for real step masks $f$, the unfolded quadratic reading has the positive spectral representation
\begin{equation}
J_\mu(f) = \int_{[0,\infty]} \frac{4\mu^2}{t^2 + 4\mu^2}\, d\sigma_f(t),
\qquad \sigma_f \ge 0.
\label{eq:spectral_J}
\end{equation}
Because the kernel in Eq.~\eqref{eq:spectral_J} is bounded on compact subsets of $\RePart\mu>0$, agreement on the small positive interval from Eq.~\eqref{eq:bulk_cauchy} extends ordinary bulk convergence analytically to all $\RePart\mu>0$. Finally, sending $\mu\downarrow 0$ selects the spectral atom at $t=0$ (polarized via $1_A\pm 1_B$), while the Ward identity and the $\mu$-uniform summable tail~\eqref{eq:ke_uniform_tail} preserve unit total mass and imply Eq.~\eqref{eq:ke_exp_moment} without assuming positivity of a supersymmetric eigenfunction expansion.

\subsection{Diagnostics of the proposed slow branch}

Two elementary calculations illuminate where the slow branch in Eq.~\eqref{eq:ke_claim} entered (Supplemental Material, Part~II, Appendix~K, Sec.~8). First, KE's large-radius equation solves a local differential equation without global small-radius matching, and infers a branch-point discontinuity at $\kappa = i(1+\rho^2)/4$ from a logarithm in the \emph{value} of an inverse at zero offset. Setting $c_1 = e^y$ for the noncompact cooperon coordinate, conjugating by $c_1^{3/2}$, and putting $z = (1+\rho^2)/4 + i\kappa$ converts the reduced inverse into the resolvent of $-\partial_y^2 + 9/4 + X_{\mathrm{KE}}^2 e^{2y} + z$. Its regular lower and decaying upper continuation has Bessel order $\sqrt{9/4 + z}$, matches KE's zero-offset logarithm, and is nevertheless \emph{analytic} at $z=0$. Second, inferring enhanced distant weight from two-level hybridization overlooks normalization: in a real doublet perturbed by a linear orbital Hamiltonian (which is imaginary antisymmetric), a real rotation producing two split peaks leaves the off-diagonal magnitude $|w|$ invariant, and integrating the sum of the two peak-weight products over flat detuning gives $\pi|w|$ identically, independent of level shifts. Theorem~\ref{thm:ke} excludes the slow branch directly in the full physical matrix element regardless of either reduced diagnostic.

\section{Comparison with transmission experiments, fixed-width strips, and reciprocal transfer}
\label{sec:comparison}

\subsection{Precision comparison with Schomerus--Beenakker and related probes}

\begin{table*}[t]
\caption{Summary of the open Landauer conductance experiments of Schomerus and Beenakker (SB)~\cite{SB2000} and the regimes tested.}
\label{tab:sb}
\begin{ruledtabular}
\begin{tabular}{lll}
SB figure & Setup and observable & Scale / flux grid \\
\hline
Figs.~1--2 & 5 modes, $W=13a$, fitted $\ell=65a$, & $\xi_1=390a$, $\xi_2=650a$ \\
 & mean $\log g$ to $\sim 150\xi_1$ & (ratio $5/3$) \\
Fig.~3 & 50-mode cavity chain, mean $\log g$ & Weak-field inset \\
 & to $\sim 100\xi_1$ & (scattering crossover) \\
Fig.~4 & 5-mode $\log\mathbb{E}g$ to $\sim 20\xi_1$ & Rectangular flux \\
 & & $0, 5, 25, 50, 125\,\Phi_0$ \\
\end{tabular}
\end{ruledtabular}
\end{table*}

Table~\ref{tab:sb} summarizes the numerical experiments of Schomerus and Beenakker~\cite{SB2000}, who measured the single-spin Landauer trace $g = \tr(\mathsf{t}^*\mathsf{t})$ and found a smooth crossover of the mean log slope with no late jump to the unitary slope at weak field. Two distinctions are essential for interpreting the KE--SB debate. First, the often-cited $14\xi_1$ comparison at rectangular flux $W\xi_1 H/\Phi_0 = 0.05$ belongs to SB Eq.~(1) and the \emph{mean logarithm} experiment, whereas KE~\cite{KE2000} left the typical log distribution open after their Eq.~(80). Second, in SB Fig.~4 for the \emph{arithmetic mean} $\log\mathbb{E}g$, the smallest nonzero rectangular flux sampled was $5\Phi_0$, a hundred times larger, and SB distinguished their fitted quasi-1D scaling length $\ell = 65a$ from a transport mean free path. Thus SB's finite-flux data did not fix the transverse-diffusion calibration or the weak-field neighborhood of Theorem~\ref{thm:ke}.

In their Comment~\cite{KEComment2000}, Kolesnikov and Efetov argued that open-lead level broadening above $X_{\mathrm{KE}}^2 E_c$ smears the two-scale effect. For an isolated Lorentzian level of escape width $\Gamma$ and unchanged residue, the integrated estimator~\eqref{eq:loss_dilation} is indeed multiplied by $\eta/(\eta+\Gamma/2)$. Theorem~\ref{thm:ke}, however, works in the closed wire and resolves the pole in the order $\mu\downarrow 0$ with $\mu/X_{\mathrm{KE}}^2\to 0$, far below $X_{\mathrm{KE}}^2 E_c$, yet still rules out Eq.~\eqref{eq:ke_claim}.

Other spectral and dynamical probes weight the same eigenfunctions differently and must not be conflated with Eq.~\eqref{eq:C_lev} or Eq.~\eqref{eq:ke_corr}:
\begin{itemize}
\item Klesse and Zirnbauer~\cite{KZ2001} derived an exact point-contact relation using reflection phases at two single-link contacts; its half-moment identity weights the rooted intensity ratio $\rho_l \rho_m / (\rho_l + \rho_m)$, rather than the plain two-point product $\rho_l \rho_m$ normalized over the whole wire.
\item Weiss, Kottos, and Geisel~\cite{WKG2000} studied band-matrix wavepacket spreading (snapshot at $t=10^4$ and disorder-averaged profiles comparing center and wing slopes, which already differ in pure symmetry classes); for a simple finite spectrum, the infinite-time Ces\`aro average removes off-diagonal phases only after integrating over energy, unlike the fixed-energy correlations~\eqref{eq:C_lev} and~\eqref{eq:ke_corr}.
\item Kettemann~\cite{Kettemann2000} and Kettemann and Mazzarello~\cite{KM2002} studied averaged spectral-determinant autocorrelations in a compact sector with an energy gap, lacking the two commuting sources of Eq.~\eqref{eq:ke_action}; see also Kettemann's review~\cite{Kettemann2023} of the two-scale history.
\item Tamura and Ando~\cite{TamuraAndo1993} used a velocity-overlap magnetic scale with a closure for channel orientations, whereas our analysis retains the dynamical orientation degrees of freedom explicitly through Eqs.~\eqref{eq:m_net}, \eqref{eq:bg_Gamma}, and~\eqref{eq:suscept}.
\item Related single-channel, few-mode, spin-magnetic, band-matrix, and pure-class studies address distinct observables or symmetry regimes: local versus averaged single-channel density~\cite{Schomerus2001}, few-mode boundary disorder where the mean free path varies with field~\cite{GMGW2002}, chiral-to-standard single-channel crossover~\cite{RMF2004}, spin-dependent magnetic disorder~\cite{PC2012}, pure-class dynamical return~\cite{KO2017}, critical unitary band matrices on a ring~\cite{GR2026}, and finite-channel white-noise Riccati and stationary admittance laws in pure Dyson classes~\cite{FLD2026,Fyodorov2026}.
\end{itemize}

To test the exclusion of Eq.~\eqref{eq:ke_claim} without fitting a mixture of two exponentials, two discriminating readings are available (Supplemental Material, Part~II, Technical Summary Sec.~8): at any specified field $X_{\mathrm{KE}}$, verifying the finite-block inequality $A_p \mathcal{B}_p(a; X_{\mathrm{KE}}, 0) < e^{-a/4}$ at a single fixed length $a$ suffices by continuity and Eq.~\eqref{eq:block_prod} to exclude a positive $e^{-|s|/4}$ tail at that field; alternatively, resolving a single normalized eigenstate along the scaling line $s = 16\log(1/X_{\mathrm{KE}})$ would yield rate $3/8$ under a uniform version of Eq.~\eqref{eq:ke_claim} versus at least $1/2$ by Eq.~\eqref{eq:ke_uniform_tail}.

\subsection{Fixed-width lattice strips with nonvanishing disorder}
\label{sec:strip}

The weak-disorder wide limits of Secs.~\ref{sec:model}--\ref{sec:strict} and the transverse diffusion projection of Sec.~\ref{sec:ke} can both be contrasted with ordinary disorder at fixed strip width $W$, requiring no weak-disorder scaling, no fast mixing, no all-modes-open restriction, and no angular isotropy (Supplemental Material, Part~II, Appendix~S).

Consider a square-lattice strip of fixed width $W$, unit nearest-neighbor hoppings, hard side walls, and uniform plaquette phase $\beta$, with iid site energies that are either Gaussian of any fixed positive variance or uniform on a fixed positive-width interval. In the uniform (box) case, assume there exists an interior constant $v_0$ of the interval for which $E$ lies strictly inside a propagating band of the constant-$v_0$ strip at zero field. Clean ideal leads have at least one propagating mode away from band thresholds (other modes may be evanescent). Close the strip by hard end walls and define the normalized bond mass $F_j = (\|\psi_j\|^2 + \|\psi_{j+1}\|^2)/2$ (with $\sum_j F_j = 1$, including end bonds to zeros). Observe two interior bond sections separated by $l$ layers, leaving at least three layers on each exterior side and arbitrary additional exterior lengths. Let $G$ be the physical Landauer conductance and $\mathcal{E}_0 f = \mathbb{E}\sum_\alpha \delta(E - E_\alpha) F_0 f_\alpha$ the unnormalized rooted spectral functional, with $Y_l = F_l/F_0$.

\begin{theorem}[Fixed-width strips at weak field]
\label{thm:strip}
Under the fixed-width strip hypotheses above, let $P(p) = -\lim_{l\to\infty} l^{-1}\log\mathbb{E}g_l^p$ ($0<p<1/2$) denote the zero-field full-port transmission pressure (analytic and symmetric about $1/2$ for Gaussian disorder), let $P(1/2) = \lim_{p\uparrow 1/2} P(p) > 0$, and let $\gamma_1 > 0$ be the smallest positive zero-field Lyapunov exponent per layer. For all sufficiently large $l$ and small $|\beta|$, the root mass $\mathcal{E}_0 1$ is bounded above and away from zero uniformly in both exterior lengths. Along every joint sequence $\beta\to 0$ and $l\to\infty$ with arbitrary exterior lengths,
\begin{align}
-l^{-1}\log\mathbb E G^p,\;-l^{-1}\log\mathcal E_0Y_l^p
&\to P(p), \nonumber \\
-l^{-1}\log\mathbb E G^k &\to P(1/2),\nonumber \\
-l^{-1}\log\mathbb E\sum_\alpha \delta(E-E_\alpha) F_0^k F_l^k
&\to P(1/2), \nonumber \\
-l^{-1}\log G,\;-l^{-1}\log Y_l
&\to 2\gamma_1,
\label{eq:strip_rates}
\end{align}
for $0 < p < 1/2$ in the first line and $k \ge 1$ in the second and third lines. The last line holds in probability and $L^1$ (under the normalized rooted law for $Y_l$), and the open second line extends to all $k\ge 1/2$. For Gaussian disorder $2\gamma_1 = P'(0)$.
\end{theorem}

The large-$l$ requirement on $\mathcal{E}_0 1$ is genuinely necessary for box disorder: a hard-wall strip of width $W=2$ and length $11$ at $\beta=0$ with uniform site energies in $[-0.01,0.01]$ and $E=0.2$ has two propagating lead channels, yet all clean eigenvalues $\pm 1 + 2\cos(j\pi/12)$ lie at least $0.2$ away from $E$, forcing $\mathcal{E}_0 1 = 0$ identically even with three exterior layers on each side.

The proof of Theorem~\ref{thm:strip} uses a finite $h$-layer random connector between transfer blocks, symplectic simplicity of the zero-field Lyapunov spectrum (Goldsheid and Margulis~\cite{GM1989}; Macera and Sodin~\cite{MS2021}), scalar spectral averaging on a finite patch, and a reverse lower bound constructed by concatenating capped blocks through tunable simple levels whose probability cost per block equals one power of its transmission amplitude while keeping the global eigenstate norm bounded as the number of blocks grows. Here constants depend on $W$ and the disorder strength, and the ratio $P(1/2)/(2\gamma_1)$ is not fixed universally at finite disorder.

\subsection{Reciprocal transfer diffusion and the filtered strip}
\label{sec:transfer}

Finally, we record the exact closed-wire moment table for the equal-speed transfer diffusion Eq.~\eqref{eq:inv_sde} itself, with left Stratonovich increment
\begin{equation}
i\varepsilon\Sigma\,dx +
\begin{pmatrix}
i b_{\mathrm{t}}\,dH/n & dB \\
dB^* & i b_{\mathrm{t}}\,dH^T/n
\end{pmatrix},
\qquad b_{\mathrm{t}}^2 = \frac{n m^2}{4(n-1)},
\label{eq:full_transfer}
\end{equation}
where $\Sigma = \operatorname{diag}(1,-1)$ and noises are shared across all detunings $\varepsilon$ (Supplemental Material, Part~I, \emph{Open transmission and the half-order pressure}, Eq.~(P1); Part~II, Appendix~T, Appendix~J, and Appendix~L). Terminate the closed wire at both ends by independent reciprocal Haar mirrors $U U^T$ with zero scaled delay. Writing $I(z)$ for the normalized total directed intensity of a closed eigenstate, define the local spectral law $\mathbb{E}_a f = (\pi/n)\mathbb{E}\sum_j \delta(\varepsilon - \varepsilon_j) I_j(a) f_j$, ratio $Y_x = I(x)/I(0)$, and same-state moment $C_k(x) = \mathbb{E}_0[I(0)^{k-1} I(x)^k]$.

\begin{theorem}[Closed and open rates in the reciprocal transfer diffusion]
\label{thm:transfer}
In Eq.~\eqref{eq:full_transfer} with independent reciprocal Haar end mirrors, let $n,x\to\infty$ at arbitrary relative speeds and $m\to M\in[0,\infty]$. Uniformly over arbitrary exterior lengths beyond the two probes, the negative logarithmic decay rates per unit $x$ converge to the values listed in Table~\ref{tab:transfer}, where $L_M(p)$ and $L_*(M) = L_M(1/2)$ are the open exponents of Theorem~\ref{thm:open}. The same rates hold for distinct interior sections of the filtered lattice strip~\eqref{eq:filtered_pot} with hard walls in the ordered limit $\lambda\downarrow 0$, then $\eta\downarrow 0$, then shrinking scaled energy window, and finally $n,x\to\infty$.
\end{theorem}

\begin{table*}[t]
\caption{Limiting negative log decay rates per unit $x$ in the reciprocal transfer diffusion~\eqref{eq:full_transfer} and filtered strip~\eqref{eq:filtered_pot} (Theorem~\ref{thm:transfer}), uniformly over both exteriors, with $L_M(1/2) := L_*(M)$.}
\label{tab:transfer}
\begin{ruledtabular}
\begin{tabular}{ll}
Quantity & Limiting rate per unit $x$ \\
\hline
Ratio moment $\mathbb{E}_0 Y_x^p$ ($0 < p < 1$) & $L_M(\min(p,1-p))$ \\
Same-state density $C_k(x)$ ($k \ge 1$) & $L_*(M)$ \\
Mixed intensity $\mathbb{E}_0\bigl[I(0)^u I(x)^v\bigr]$ ($u\ge 0,\,v>0$) & $L_M(\min(v,1/2))$ \\
Open conductance $\mathbb{E}g^q$ ($q > 0$) & $L_M(\min(q,1/2))$ \\
\end{tabular}
\end{ruledtabular}
\end{table*}

Table~\ref{tab:transfer} makes the interplay between normalization and moment order transparent: absolute intensities saturate at $L_*(M)$ for all $v\ge 1/2$, whereas dividing by the root intensity $I(0)$ reflects the moment order across $1/2$ via re-rooting ($p\leftrightarrow 1-p$). The proof in Supplemental Material, Part~II (Appendix~T and Appendix~J) uses the exact same phase-speed cancellation and midpoint-tilting architecture as Sec.~\ref{sec:closed_proof} (plus an independent proof via clipped open blocks that invokes Eq.~\eqref{eq:sat_ineq}), while Appendix~L lifts the energy derivative and single-layer marks from the filtered strip~\eqref{eq:filtered_pot} to Eq.~\eqref{eq:full_transfer}.

Crucially, Theorem~\ref{thm:transfer} cannot be applied to the unfiltered iid strip~\eqref{eq:lattice} merely because both strips share the same single-energy open conductance law $G_M(X)$ in Theorem~\ref{thm:open}. Removing the forward filter changes the physical field clock from Eq.~\eqref{eq:filt_coords} to Eq.~\eqref{eq:iid_coords}, retains deterministic mode-dependent speeds $D$ in the energy insertion, and replaces reciprocal Haar mirrors by fixed hard walls whose scalar phase symmetry at positive spectral width alters the boundary condition. That is why Theorem~\ref{thm:closed} had to be proved directly in the anisotropic iid site diffusion with its own width-uniform projection bound and hard-wall preparations.

\section{Concluding remarks}
\label{sec:concl}

Across the four regimes analyzed in this work---the transversely ballistic iid Anderson strip (Theorems~\ref{thm:open}--\ref{thm:strict}), the transversely diffusive KE supersymmetric model (Theorem~\ref{thm:ke}), the fixed-width strip at nonvanishing disorder (Theorem~\ref{thm:strip}), and the filtered reciprocal transfer diffusion (Theorem~\ref{thm:transfer})---the response of the two localization lengths to a real orbital field follows one consistent physical principle.

In a metal, interference reacts to flux accumulated across the full sample length ($L/L_B$). Once the wire localizes, both the typical amplitude length and the far-tail decay length of averaged intensities react instead to the magnetic length measured against the localization length ($\xi/L_B$), and on the same lattice strip removing the leads leaves the exponential decay length of the averaged single-eigenstate intensity correlation identical to that of the arithmetic mean conductance. In the ballistic strip this common decay rate moves strictly inside $(1/4,1/2)$ at every finite positive $M = \lim(\xi/L_B)$ and approaches $1/4$ as $\Theta(1/M)$ at strong breaking; in the distinct transversely diffusive KE model, all spatial exponential moments below order $1/2$ stay finite near zero field, ruling out a weak-field $1/4$ tail. Separating the physical calibration of $L_B$, the order of limits, and the distinction between typical logarithms and globally normalized spectral averages reconciles open magnetoconductance with closed eigenstate localization throughout the crossover.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing numerical computing services and AI infrastructure. The \href{https://zenodo.org/records/25917824/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25917824}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations and to the numerical experiments. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}